\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[top=24mm,bottom=24mm,left=26mm,right=26mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{21,48,65}
\definecolor{sea}{RGB}{0,94,99}
\usepackage[bookmarksnumbered=true,colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,pdfauthor={Yiran Lv},pdftitle={Statistical pressure for Sturmian spectra}]{hyperref}
\allowdisplaybreaks[2]
\newcommand{\head}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cI}{\mathcal I}\newcommand{\cP}{\mathcal P}\newcommand{\cM}{\mathcal M}
\newcommand{\cE}{\mathcal E}\newcommand{\law}{\mathfrak m}
\newcommand{\dH}{\dim_{\mathrm H}}\newcommand{\dP}{\dim_{\mathrm P}}
\newcommand{\dB}{\overline{\dim}_{\mathrm B}}\newcommand{\db}{\underline{\dim}_{\mathrm B}}
\newcommand{\eps}{\varepsilon}\newcommand{\id}{\mathbf 1}
\newcommand{\I}{\mathrm{I}}\newcommand{\II}{\mathrm{II}}\newcommand{\III}{\mathrm{III}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\asinh}{\operatorname{arsinh}}

\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\begin{document}
\begin{center}
{\LARGE\bfseries\color{ink}Statistical pressure for Sturmian spectra}\\[6pt]
{\large Angular coordinates, continued fractions and loss of logarithmic moment}\\[8pt]
{\large\bfseries\color{ink}Yiran Lv}\\[4pt]
{\small\color{sea}\textsc{Proposed proofs for independent checking}}
\end{center}
\noindent
For $\alpha=[0;a_1,a_2,\ldots]$ irrational, $V>0$ and $\omega\in\T$ let
\[
 (H_{\alpha,V,\omega}f)_j=f_{j-1}+f_{j+1}
   +V\id_{[1-\alpha,1)}(j\alpha+\omega\bmod 1) f_j .
\]
Write $\Sigma_{\alpha,V}$ for the phase-independent spectrum. We investigate whether the statistical pressure argument for the critical almost Mathieu operator in \cite{Lv} extends to this family. The key estimate proposed here is an angular contraction with constant $2/\sqrt{V^2+4}$, independent of the partial quotients. Two overlapping families of intervals suffice. The companion paper \emph{Sturmian spectra and the Gauss map} uses the same angular coordinates to prove almost sure constancy of the Hausdorff dimension directly by comparing covers.

\section{Statements and consequences}\label{statements}
Let $\Omega=\N^{\N}$, $\N=\{1,2,\ldots\}$, with left shift $S$. Set
\[
 x(a)=\log(1+a_1),\qquad
 m_n=\frac1n\sum_{i=1}^n\log(1+a_i),\qquad
 \cE_n=\frac1n\sum_{i=0}^{n-1}\delta_{S^ia}.
\]
Let $\mathfrak M$ consist of all invariant probabilities of finite $x$-moment, with the topology of weak convergence plus convergence of that moment. We use weak convergence on the larger space of all invariant probabilities.

\begin{thm}[Statistical law]\label{main}
For every $V>0$ there is a function $\cP_V(s,\law)$ for $s\ge0$, $\law\in\mathfrak M$, jointly continuous in $(V,s,\law)$, affine in $\law$, convex and strictly decreasing in $s$. Its unique zero $D_V(\law)$ is in $(0,1)$ and varies continuously in $(V,\law)$.
Suppose
\begin{equation}\label{UI}
 \lim_{M\to\infty}\limsup_{n\to\infty}
 \frac1n\sum_{i=1}^n x(S^{i-1}a)\id_{\{x(S^{i-1}a)>M\}}=0 .
\end{equation}
If $\cE_n\to\law$ weakly, then
\[
 \boxed{\dH\Sigma_{\alpha,V}=\db\Sigma_{\alpha,V}
  =\dB\Sigma_{\alpha,V}=\dP\Sigma_{\alpha,V}=D_V(\law).}
\]
Under \eqref{UI}, even without convergence, the set $\cM_\alpha$ of weak limit points is compact and nonempty, and
\begin{equation}\label{extrema}
 \dH\Sigma_{\alpha,V}=\min_{\law\in\cM_\alpha} D_V(\law),
 \qquad
 \dP\Sigma_{\alpha,V}=\dB\Sigma_{\alpha,V}=\max_{\law\in\cM_\alpha}D_V(\law).
\end{equation}
These dimension identities hold in every open interval meeting the spectrum.
\end{thm}

The interval construction in Sections~\ref{angles}--\ref{cover} assigns a finite family $\cI(w)$ to each digit word $w$. Count intervals with their labels, and put
\[
 Z(w,s)=\sum_{I\in\cI(w)}|I|^s,\quad R(w,s)=\log Z(w,s),\quad
 \widetilde R(w,s)=R(w,s)-(1-s)\sum_{a_i\in w}\log(1+a_i),
\]
where the sum counts positions and $|w|$ denotes digit length. Subscripts $n$ mean $w=a_1\cdots a_n$. Write $\law_w$ for the invariant probability obtained by uniform sampling of the cyclic shifts of the periodic repetition of $w\ne\varnothing$.

\begin{thm}[Finite words and arbitrary frequencies]\label{full}
There is a weakly continuous affine function $\mathcal B_V(s,\cdot)$ on \emph{all} invariant probabilities, jointly continuous in the parameters, such that
\begin{align}
 |R(uv,s)-R(u,s)-R(v,s)|&\le C,\label{product}\\
 |\widetilde R(w,s)-|w|\mathcal B_V(s,\law_w)|&\le C,\label{per}\\
 \cP_V(s,\law)&=\mathcal B_V(s,\law)+(1-s)\int x\,d\law \quad(\law\in\mathfrak M).\label{cent}
\end{align}
The constants are uniform on compact $(V,s)$-sets in $(0,\infty)\times[0,\infty)$.
Without any assumption on the digits, form a set of numbers as follows.
For each joint limit $(\cE_{n_j},m_{n_j})\to(\law,b)$ with $b<\infty$, take the unique zero in $(0,1)$ of
\begin{equation}\label{defect}
 \boxed{\mathcal B_V(s,\law)+(1-s)b
   =\cP_V(s,\law)+(1-s)\left(b-\int x\,d\law\right).}
\end{equation}
Include $1$ if $\limsup m_n=\infty$.
The resulting set is nonempty and compact. Its minimum is $\dH\Sigma_{\alpha,V}$ and its maximum is both $\dP\Sigma_{\alpha,V}$ and $\dB\Sigma_{\alpha,V}$, locally as well. In particular, writing $\alpha^{(n)}=[0;\overline{a_1,\ldots,a_n}]$,
\begin{equation}\label{periodic}
 \dH\Sigma_{\alpha,V}=\liminf_n \dH\Sigma_{\alpha^{(n)},V},\qquad
 \dB\Sigma_{\alpha,V}=\limsup_n \dH\Sigma_{\alpha^{(n)},V}.
\end{equation}
\end{thm}

\head{A test that detects the extra parameter}
Put $a_i=1$ except at $i=k^2$, where $a_{k^2}=\lceil\exp(2ck)\rceil$, $c>0$. Every finite word has the same limiting frequency as in $\overline1$, but $m_n\to\log 2+c$ because $\sum_{k\le\sqrt n}2ck=cn+O_c(\sqrt n)$. All four dimensions are the zero of
\[
 \cP_V(s,\delta_{\overline1})+c(1-s).
\]
This zero increases strictly from the Fibonacci dimension to $1$ as $c$ increases from zero to infinity. The same example with polynomially growing exceptional digits has the Fibonacci dimension.

\head{Nonergodic laws}
Concatenate $1^k2^k(k+2)$, or $2^k1^k(k+3)$, for $k=1,2,\ldots$, with parentheses denoting one digit. At most $O_h(\sqrt n)$ of the first $n$ windows of length $h$ touch a junction or an exceptional digit. The exceptional logarithms total $O(\sqrt n\log(n+1))$. The common dimension is the zero of the sum of the two periodic pressures for $\overline1$ and $\overline2$.

\begin{cor}\label{bell}
For any ergodic Gauss-invariant probability of finite logarithmic moment there is one full-measure set on which the four dimensions agree for every $V>0$ and equal $D_V$ of the coded law. In particular this holds for Lebesgue almost every frequency.
\end{cor}
\begin{proof}
Let $\law$ be the coded law. Birkhoff's theorem for the countable family of all finite cylinder indicators and all $x\id_{\{x>M\}}$, $M\in\N$, gives a single set of full measure. At every point of this set,
\[
 \cE_n([w])\longrightarrow\law([w])\quad(w\text{ finite}),\qquad
 \lim_{n\to\infty}\int x\id_{\{x>M\}}\,d\cE_n
 =\int_{\{x>M\}}x\,d\law \xrightarrow[M\to\infty]{}0 .
\]
Every open set is a countable disjoint union of prefix cylinders. For an open set $U=\bigsqcup_i [w_i]$ and each finite subcollection $F$,
\[
 \liminf_n\cE_n(U)\ge\sum_{i\in F}\law([w_i]).
\]
Taking the supremum over $F$ gives $\liminf_n\cE_n(U)\ge\law(U)$, so $\cE_n\to\law$ weakly. The second limit gives \eqref{UI}. Neither condition involves $V$, and Theorem~\ref{main} now applies at each such point for every $V>0$.
For the ergodic Gauss probability $d\gamma=d\alpha/((1+\alpha)\log 2)$, the interval $(0,1/k]$ has measure $\gamma\{a_1\ge k\}=\log(1+1/k)/\log 2$. Therefore
\[
 \int x\,d\gamma
 =\sum_{k\ge1}\log(1+1/k)\,\gamma\{a_1\ge k\}
 =\frac{\sum_{k\ge1}\log^2(1+1/k)}{\log 2}<\infty .
\]
Here $x=\sum_{k=1}^{a_1}\log(1+1/k)$. Equivalence of $\gamma$ and Lebesgue measure proves the last assertion.
\end{proof}

\head{Background and scope}
The three types, generating bands, distortion estimates and pre-dimension method in the large coupling setting go back to Raymond and to Liu--Qu--Wen \cite{LQW}. See in particular \cite[Sections 3 and 9]{LQW}. Cao--Qu \cite{CQ} develop the almost sure pressure formula for $V\ge24$ and prove an upper concatenation bound. Band--Beckus--Loewy \cite{BBL} study band hierarchies for all nonzero couplings. Jang--Luna \cite{JL} compare spectra after a shift for bounded digits by stable holonomy. We will need neither lengths of gaps nor the holonomy theorem. The geometry below is meant to supply the input to a statistical pressure argument. No priority claim is made.

\section{The angle equation}\label{angles}
\subsection{The trace criterion and coordinates}
Use the full trace convention of \cite[Section 2.1]{JL}. Set
\[
 P_0=(2,E,E-V),\quad P_n=T_{a_n}P_{n-1},\quad
 T_a(x,y,z)=(y,h_a,h_{a+1}),
\]
where
\[
 h_0=x,\qquad h_1=z,\qquad h_{j+1}=yh_j-h_{j-1}.
\]
Here $x,y,z$ are coordinate variables. They satisfy
\begin{equation}\label{surface}
 x^2+y^2+z^2-xyz=4+V^2 .
\end{equation}
Write $Y_n(E)$ for the second coordinate of $P_n$. For clarity, with
\[
 A_b=\begin{pmatrix}E-b&-1\\1&0\end{pmatrix},\quad
 M_{-1}=A_V A_0^{-1},\quad M_0=A_0,\quad M_n=M_{n-2}M_{n-1}^{a_n},
\]
Cayley--Hamilton gives $P_n=(\tr M_{n-1},\tr M_n,\tr(M_{n-1}M_n))$ and $M_1=A_V A_0^{a_1-1}$. We use the spectral criterion $E\in\Sigma_{\alpha,V}$ precisely when $(P_n)_{n\ge0}$ is bounded, and the zero Lebesgue measure of $\Sigma_{\alpha,V}$. See \cite{DL,BIST} and \cite[Theorem 2.1]{JL} for the convention.

For a spectral energy, $|Y_n(E)|\le2$ infinitely often. Indeed, if $|x|\le2$ and $|y|>2$ at a digit $a$, the first $1\le j\le a$ with $|h_j|>2$ would give
\[
 |h_{j+1}|\ge |y||h_j|-2>\max(|y|,|h_j|).
\]
Then $(h_j,y,h_{j+1})$ lies in the set $|x|,|y|>2,\ |z|>\max(|x|,|y|)$. The map $(x,y,z)\mapsto(z,y,yz-x)$ and the interchange of $x,y$ preserve this set. Each application of the former increases $|z|$ by at least the factor $\min(|x|,|y|)-1>1$, with the minimum nondecreasing. This contradicts boundedness since $T_a$ is $a$ applications followed by the interchange. Starting with $x=2$, one has $|x|\le2$ or $|y|\le2$ at every digit, and $x$ at the next digit equals $y$ at the current one.

Set
\[
 R_\sigma(u,v)=uv/2+\sigma\sqrt{V^2+(4-u^2)(4-v^2)/4}
 \qquad (|u|,|v|\le2,\ \sigma=\pm1).
\]
The sign labels a root of a quadratic. It need not be the sign of its value.
We work modulo the four sign changes $(x,y,z)\mapsto(\epsilon x,\delta y,\epsilon\delta z)$, $\epsilon,\delta\in\{\pm1\}$. Each $T_a$ takes sign-related inputs to sign-related outputs, with the new signs determined by the old signs and $a$. Indeed $h_j$ picks up the factor $\epsilon\delta^j$.
The three charts for a normalized triple are
\begin{equation}\label{charts}
 \begin{array}{c|c|c}
 \text{state}&(x,y,z)&\sigma\\ \hline
 \I &(u,R_+(u,v),v)&+1\\
 \II &(R_+(u,v),v,vR_+(u,v)-u)&+1\\
 \III &(u,v,R_-(u,v))&-1
 \end{array}
\end{equation}
At the root $u=2$. The choices $\I$ and $\III$ give $E=V+v$ and $E=v$, respectively. Allow overlapping charts.

\subsection{One elementary step}
For a fixed sign $\sigma$ put
\[
 U_0=u,\qquad U_1=R_\sigma(u,v),\qquad U_{j+1}=vU_j-U_{j-1}.
\]
For $q\ge2$ choose a label $1\le l<q$. The output pair is $(v,v')$ with $v'=\sigma(-1)^{l+1}U_q$. The branch is specified by the following equation, with angles in $[0,\pi]$.
\begin{align}
 u=2\cos\phi,\quad v=2\cos\theta,\quad v'=2\cos\psi,\quad
 \beta(t,\theta)&=\arcsin\frac{2\cos t\sin\theta}{\sqrt{V^2+4\sin^2\theta}},\label{beta}\\
 \boxed{q\theta+\beta(\psi,\theta)+\sigma\beta(\phi,\theta)=l\pi.}\label{phase}
\end{align}
Use the principal arcsine. For $0<\theta<\pi$ the recurrence gives
\[
 U_j=\frac{\sigma\sqrt{V^2+4\sin^2\theta}}{\sin\theta}
       \sin\big(j\theta+\sigma\beta(\phi,\theta)\big).
\]
The formula holds at $j=0,1$ and obeys the recurrence. Substitution of \eqref{phase} yields, with $\epsilon=\sigma(-1)^{l+1}$,
\begin{equation}\label{neighbor}
 \epsilon U_q=v',\qquad
 \epsilon U_{q-1}=R_+(v,v'),\qquad \epsilon U_{q+1}=R_-(v,v').
\end{equation}

\begin{lem}[Uniform angular contraction]\label{angle}
For every $\phi,\psi\in[0,\pi]$ there is exactly one solution of \eqref{phase} in $(0,\pi)$. Writing $\theta=f(\phi,\psi)$ and
\[
 \kappa=\frac{2}{\sqrt{V^2+4}}<1 ,
\]
one has $|f_\phi|,|f_\psi|\le\kappa/2$. The bounds are uniform in $q,l,\sigma$.
\end{lem}
\begin{proof}
Write $D$ for the $\theta$-derivative of the left side of \eqref{phase} with its neighbors fixed. For $0<\theta<\pi$ direct differentiation gives
\begin{align}
 \beta_t(t,\theta)&=-\frac{2\sin t\sin\theta}{\sqrt{V^2+4\sin^2t\sin^2\theta}},\label{partials}\\
 \beta_\theta(t,\theta)&=
  \frac{V^2}{V^2+4\sin^2\theta}\cot\theta\,\tan\beta(t,\theta) .\notag
\end{align}
Thus $|\beta_t|\le\kappa$ and
\[
 |\beta_\theta|\le \frac{2V|\cos\theta|}{V^2+4\sin^2\theta}
       \le \tfrac12|\cot\theta|.
\]
At a root with $\theta\le\pi/q$, the sum $\beta(\psi,\theta)+\sigma\beta(\phi,\theta)=l\pi-q\theta$ is nonnegative. The corresponding sum of tangents has the same sign by oddness and monotonicity. Hence $D\ge q$. For $\theta\ge\pi-\pi/q$ both signs reverse and again $D\ge q$. In the remaining region $q\ge3$ and
\[
 D\ge q-\cot(\pi/q)\ge q(1-1/\pi)>2 .
\]
In particular $D\ge2$ at every zero and $D\asymp_V q$. The left side minus $l\pi$ has opposite signs at $0,\pi$, and every zero is an upward crossing. This proves uniqueness. Implicit differentiation and \eqref{partials} give the asserted bound.
\end{proof}

\subsection{Reading the digits}
A digit is one level of the tree. It can take several elementary steps of \eqref{phase}, or none. The following table specifies the entire tree.
\begin{equation}\label{edges}
 \begin{array}{c|c|c|c}
 \text{transition at }a&\text{elementary steps}& (q,\sigma)&\text{number of choices}\\ \hline
 \I\to\II & a-1 &(2,+)&1\\
 \II\to\I &1&(a+2,+)&a+1\\
 \II\to\III&1&(a+1,+)&a\\
 \III\to\I&1&(a+1,-)&a\\
 \III\to\III&1&(a,-)&a-1
 \end{array}
\end{equation}
The last row is absent for $a=1$. Each single-step row uses all $l=1,\ldots,q-1$. In the first row every step uses $l=1$.

To verify the table, in state $\III$ one has $h_j=U_j$, and in state $\II$ one has $h_j=U_{j+1}$. If the target is $\I$, the last two raw entries of $T_a$ are $U_{q-1},U_q$. If it is $\III$ they are $U_q,U_{q+1}$. Multiplying these two entries by $\epsilon$ gives precisely \eqref{charts} by \eqref{neighbor}. From $\I$ one starts with $(h_0,h_1)=(u,v)$ and $y=R_+(u,v)$. Each step $(q,\sigma,l)=(2,+,1)$ replaces $(h_{j-1},h_j)$ by $(h_j,h_{j+1})$ and keeps $y=R_+(h_j,h_{j+1})$. After $a-1$ steps one has $(h_{a-1},h_a)$, and the triple $(y,h_a,yh_a-h_{a-1})$ is in chart $\II$. For $a=1$ the pair is unchanged.

\head{Intervals}
For a finite path with $m$ elementary steps fix $\theta_{-1}=0$ and $v_m=2\cos\theta_m\in[-2,2]$. Solve
\begin{equation}\label{boundary}
 \theta_i=f_i(\theta_{i-1},\theta_{i+1}),\qquad 0\le i<m .
\end{equation}
The right side contracts the closed angle cube in the sup norm by Lemma~\ref{angle}. Its unique fixed point varies continuously with the data, including $V>0$. Put $v_i=2\cos\theta_i$. The image of the final coordinate $v_m$ under $E=v_0$ or $V+v_0$, according to the root, is the labeled interval $B$. For $m=0$ the map has slope one. A prolongation of a path yields a subinterval by uniqueness. No disjointness or exhaustion assertion has been used.

\section{Lengths, distortion and overlap}\label{cover}
\subsection{A derivative formula without singular endpoint factors}
Write $D_i$ for the derivative $D$ at step $i$ and set
\[
 S_{ij}=\sqrt{V^2+4\sin^2\theta_i\sin^2\theta_j},\qquad
 w_{ij}=\frac{2\sin\theta_i\sin\theta_j}{S_{ij}},\qquad
 \rho_* = 1+\sqrt{1-\kappa^2}.
\]
The linearization of \eqref{boundary} in implicit form is
\[
 D_i\,d\theta_i=\sigma_i w_{i-1,i}\,d\theta_{i-1}
                 + w_{i,i+1}\,d\theta_{i+1}.
\]
Eliminating from the left with the left boundary fixed gives
\begin{equation}\label{rho}
 \rho_0=D_0,\qquad
 \rho_i=D_i-\sigma_i w_{i-1,i}^2/\rho_{i-1},\qquad
 \rho_i\ge \rho_*,\qquad \rho_i\asymp_V q_i^{\rm step}.
\end{equation}
Here $q_i^{\rm step}$ is the integer $q$ of step $i$ in \eqref{phase}, distinct from a convergent denominator. Indeed $2-\kappa^2/\rho_*=\rho_*$. In an interior terminal coordinate,
\[
 \frac{\partial\theta_0}{\partial\theta_m}
   =\prod_{i=0}^{m-1}\frac{w_{i,i+1}}{\rho_i}.
\]
Multiplying by $\sin\theta_0/\sin\theta_m$ cancels the endpoint and yields
\begin{equation}\label{weight}
 \boxed{\frac{\partial E}{\partial v_m}=\prod_{i=0}^{m-1} b_i,\qquad
 b_i=\frac{2\sin^2\theta_i}{\rho_i S_{i,i+1}}.}
\end{equation}
The right hand side extends continuously and positively to $v_m=\pm2$, giving the one-sided derivatives there. In particular each parameterization is strictly increasing. For $m\ge1$,
\begin{equation}\label{mesh}
 \prod_{i=0}^{m-1} b_i
 =\frac{2\sin\theta_0\sin\theta_{m-1}}{\rho_{m-1} S_{m-1,m}}
 \prod_{i=0}^{m-2}\frac{w_{i,i+1}}{\rho_i}
 \le\frac{2}{V\rho_*}\left(\frac{\kappa}{\rho_*}\right)^{m-1}.
\end{equation}
The only digit using no elementary step is $\I\to\II$ at $a=1$. It cannot occur twice in succession, so $m\ge\lfloor n/2\rfloor$ on a path of $n$ digits. Consequently $\max_{B\in\cI_n}|B|\le C e^{-cn}$, where one may take $c=\tfrac12\log(\rho_*/\kappa)>0$.

\begin{lem}[Distortion on a common segment]\label{distortion}
On any common segment of elementary steps, the products of $b_i$ in two paths are comparable by a factor $K(V)$ independent of the boundary data, the length, and all digits. In particular for two paths ending in the same state, the same extension has comparable relative lengths. All constants are locally uniform in $V>0$.
\end{lem}
\begin{proof}
Relabel the common segment $0,\ldots,m-1$, allowing arbitrary histories and terminal data. Write $\Delta_i=|\theta_i-\widetilde\theta_i|$. Lemma~\ref{angle} gives
\[
 \Delta_i\le(\kappa/2)(\Delta_{i-1}+\Delta_{i+1}),\qquad
 (1-\kappa)\sum_{i=0}^{m-1}\Delta_i
 \le(\kappa/2)(\Delta_{-1}+\Delta_m)\le\kappa\pi .
\]
Even when the step index $q$ is large, the logarithmic sine has no singular cost. For either neighboring angle $t$,
\[
 \left|\partial_t\log\sin f\right|
   =\left|\cot\theta\,\partial_t f\right|
   \le\frac{2}{VD}.
\]
Thus the differences of $\log\sin\theta_i$ are summable with a uniform bound. The functions $D_i-q_i^{\rm step}$, $\log S_{i,i+1}$ and $w_{i-1,i}^2$ are uniformly Lipschitz on the angle cube, by \eqref{beta}. For $i\ge1$,
\[
 |\rho_i-\widetilde\rho_i|\le
   (\kappa/\rho_*)^2|\rho_{i-1}-\widetilde\rho_{i-1}|
   +C_V(\Delta_{i-1}+\Delta_i+\Delta_{i+1}).
\]
The initial difference is bounded since the inherited correction in \eqref{rho} is bounded. Summing proves $\sum_{i=0}^{m-1}|\log b_i-\log\widetilde b_i|\le C_V$.
For a prefix and extension, compare the prefix product on the longer path to the derivative on the prefix alone, then integrate \eqref{weight} over the terminal interval of length $4$. The prefix product is comparable to the parent length divided by $4$. The remaining product is comparable to its value on any other realization of that extension. This proves the last assertion, including empty segments.
\end{proof}

\head{Relative lengths}
From $|q\theta-l\pi|\le 2\arctan(2/V)<\pi$ and $1\le l<q$,
$\sin\theta\asymp_V\sin(l\pi/q)$ by comparison of distances to $0,\pi$. Consequently the relative length of a single elementary step is comparable to
\begin{equation}\label{single}
 q^{-1}\sin^2(l\pi/q).
\end{equation}
For a run of $a-1$ steps $(2,+,1)$ one can use the constant solution $\theta_i=\pi/2$ with both endpoints $\pi/2$ and constant pivot $\rho_*$. The proof of Lemma~\ref{distortion} allows this initial pivot as it differs from $D_0=2$ by a bounded amount and obeys the same recursion thereafter. Hence on $\I\to\II$ the relative length is comparable to
\begin{equation}\label{long}
 \left(\frac{2}{\sqrt{V^2+4}+V}\right)^{a-1}
   =\exp\big(-(a-1)\asinh(V/2)\big).
\end{equation}
This comparison costs a single constant for the entire run.

\subsection{Why the intervals cover with bounded multiplicity}
\begin{prop}\label{families}
At level $n$ the intervals ending in $\II$ or $\III$ have pairwise disjoint closed images and union $\{|Y_n|\le2\}$. Those ending in $\I$ have pairwise disjoint closed images among themselves. For every infinite digit sequence
\[
 \Sigma_{\alpha,V}=\bigcap_{n\ge0}\ \bigcup_{B\in\cI_n}B .
\]
Every labeled interval has an infinite continuation and contains a spectral point.
\end{prop}
\begin{proof}
Let $N_1,N_2,N_3$ count paths by final state. At the root these counts are $(1,0,1)$. At digit $a$ they become
\[
 ((a+1)N_2+aN_3,\ N_1,\ aN_2+(a-1)N_3).
\]
Thus $N_2+N_3=q_n$ and $N_1-N_3=q_{n-1}$ at level $n$, where $q_{-1}=0,q_0=1,q_{n+1}=a_{n+1}q_n+q_{n-1}$.
The polynomial $Y_n$ is monic of degree $q_n$. At level zero the third coordinate is monic of degree $q_0+q_{-1}$. Inductively $h_j$ has leading degree $q_{n-1}+jq_n$ for $j\ge1$ by the recurrence, giving the claim at the next level.

Write $P_n=(X_n,Y_n,Z_n)$ in this paragraph. If the normalized triple is $(rX_n,sY_n,rsZ_n)$, the recurrence for $h_j$ multiplies its unnormalized value by $rs^j$. By the step formulas the next normalized triple is $(y,\epsilon h_a,\epsilon h_{a+1})$ in the current coordinates. Thus the signs relative to $P_{n+1}$ are
\[
 (s,\epsilon rs^a,\epsilon rs^{a+1}),\qquad
 \epsilon=\begin{cases}
  1 & \text{on the transition from }\I,\\
  \sigma(-1)^{l+1} & \text{otherwise}.
 \end{cases}
\]
Both roots start with $(1,1,1)$. This recursion fixes the signs from the labels alone, even if a coordinate vanishes. In \eqref{charts} the pairs $(u,v)$ are recovered from $(x,y,z)$ as $(x,z)$, $(xy-z,y)$ and $(x,y)$, respectively.

Fix $t\in[-2,2]$. Every path ending in $\II$ or $\III$ gives a root of $Y_n(E)=t$ by taking $v_m=\delta t$, where $\delta$ is the second sign at level $n$. The root is simple by differentiating $Y_n(E(v_m))=\delta v_m$ and using \eqref{weight}, with the one-sided derivative at either endpoint. Explicitly, $Y_n'(E(v_m)) E'(v_m)=\delta$.

For $V>4$ distinct paths give distinct energies. The root intervals are disjoint. At the first distinct transition from a shared prefix, the normalized parent triple is the same. A choice between $\I$ and $\III$ would require the two adjacent entries $h_a,h_{a+1}$ both in $[-2,2]$, as well as $|y|\le2$. This is impossible by \eqref{surface}, since the left side there is at most $20$ on $[-2,2]^3$. For the same target, two different labels would require the same $q\theta+\sigma\beta(\phi,\theta)$ to be within $\arctan(2/V)<\pi/2$ of two different multiples of $\pi$, again impossible.

For fixed $t$ the coincidence set of any two of these labeled roots is closed in $V>0$ by continuity and open by simplicity and local uniqueness. Hence it is empty. We have found all $q_n$ roots for every $t\in[-2,2]$. Two bands in this family sharing any energy would share a root at $t=Y_n(E)$, which was excluded. Appending a digit $1$ turns each $\I$ into $\II$ without changing its interval. This proves the claim for the second family.

Every spectral energy belongs to infinitely many of the first families by the trace criterion and the escape argument. Nesting gives membership at every level. Conversely, a point in every union has a consistent infinite path by finite branching. Its triples at digit times lie, up to signs, in the three compact chart images \eqref{charts}. The bounded-trace criterion puts it in the spectrum. Each row of the transition table has a continuation, and nested compact intervals have nonempty intersection.
\end{proof}

The multiplicity is thus at most two everywhere. For example at $V=1,a_1=1$, the interval from $\I\to\II$ is $[-1,3]$ and the one from $\III\to\I$ is $[(1-\sqrt{17})/2,0]$. Their interiors overlap. All probability estimates below concern cylinders of paths before projection to energies.

\section{Uniform concatenation}\label{concat}
All constants below can be chosen uniformly for $V$ in a fixed compact subset of $(0,\infty)$ and $0\le s\le T<\infty$. Each $B$ has positive length, and $Z(w,0)$ counts paths. An empty word gives two root intervals. The following use of the three endpoint types is related to the type sums in \cite[Section 9]{LQW}.

\begin{prop}\label{glue}
Writing $b(a)=(1+a)^{1-s}$, one has for all finite digit words $u,v$ and single digits $a$
\begin{equation}\label{basic}
 Z(ua,s)\asymp b(a) Z(u,s),\qquad
 Z(uv,s)\asymp Z(u,s)Z(v,s).
\end{equation}
For any given prefix path $p$ over $u$,
\begin{equation}\label{condupper}
 \sum_{e\text{ over }v\text{ following }p} |B_{pe}|^s
     \le C |B_p|^s Z(v,s).
\end{equation}
\end{prop}
\begin{proof}
For any one of the single-step transitions that exists, the sum of the $s$-powers of the relative lengths over its labels is comparable to $b(a)$. In fact
\[
 \sum_{l=1}^{q-1}q^{-s}\sin^{2s}(l\pi/q)\asymp_T q^{1-s}
\]
by using the middle half of the labels for the lower bound. Here $q\asymp1+a$. For $\I\to\II$ the corresponding power is bounded above by $C b(a)$ by \eqref{long}. For $s\le1$ use nesting, and for $1\le s\le T$ use exponential decay. At $a=1$ this transition has ratio one.

\head{Final types of the left word}
Write $z_i$ for the sums $|B|^s$ by terminal type, numbered $1,2,3$. Primes mean that digit $a$ has been appended. Then
\begin{align}
 z'_1&\asymp b(a)(z_2+z_3),&
 z'_3&\asymp b(a)(z_2+\id_{\{a\ge2\}}z_3),\label{forward}\\
 z'_2&\le C b(a)z_1,&
 z'_2&=z_1\quad(a=1).\notag
\end{align}
In particular $z_3\lesssim z_1$ always, including the roots. If $a\ge2$ then $z'_1\lesssim z'_3$. For $a=1$,
$z'_1\lesssim z_2+z_3\lesssim z_2+z_1\lesssim z'_3+z'_2$.
Thus $z_1\lesssim z_2+z_3$ always. Substitution in the second line yields $z'_2\lesssim z'_1$. Hence at every level
\begin{equation}\label{balance}
 z_1\asymp z_2+z_3\asymp Z(u,s).
\end{equation}
This and \eqref{forward} give the first estimate of \eqref{basic}.

\head{Initial types of the right word}
Let $F_i(v)$ be the sum of the $s$-powers of the relative lengths of all extensions over $v$ of one fixed representative parent of type $i$. Use the corresponding roots for $i=1,3$, and the child of root $1$ at digit $1$ for $i=2$. Lemma~\ref{distortion} compares the entire sum with that at any other parent of type $i$ with one uniform factor. In particular
\[
 Z(v,s)=4^s(F_1(v)+F_3(v)),\qquad F_i(\varnothing)=1 .
\]
For $v=aw$ the same one-step estimates give
\begin{align}
 F_2(aw)&\asymp b(a)(F_1(w)+F_3(w)),\label{backward}\\
 F_3(aw)&\asymp b(a)(F_1(w)+\id_{\{a\ge2\}}F_3(w)),\notag\\
 F_1(aw)&\lesssim b(a) F_2(w),\qquad F_1(1w)\asymp F_2(w).\notag
\end{align}
Thus $F_3(v)\lesssim F_2(v)$. For $a\ge2$, $F_2(aw)\lesssim F_3(aw)$. For $a=1$,
\[
 F_2(1w)\lesssim F_1(w)+F_3(w)
       \lesssim F_3(1w)+F_1(1w).
\]
Using this upper bound once in the last line of \eqref{backward} also gives $F_1(v)\lesssim F_2(v)$. Consequently $F_2(v)\asymp F_1(v)+F_3(v)$. No constants have been iterated down the word. This proves \eqref{condupper}.

Finally $Z(uv,s)\asymp\sum_i z_i F_i(v)$. The lower bound follows from
\[
 z_1 F_1(v)+(z_2+z_3)\min(F_2(v),F_3(v))
 \gtrsim Z(u,s)(F_1(v)+F_3(v)).
\]
The upper bound follows from \eqref{condupper}.
\end{proof}

\head{Two distinctions}
The lower estimate in \eqref{basic} is for the total sum. A single parent of type $\I$ may have an exponentially short child. Also, although a single digit may be arbitrarily large, the centered quantity satisfies
\begin{equation}\label{linear}
 |\widetilde R(w,s)|\le C_T(|w|+1),\qquad
 |\widetilde R(uv,s)-\widetilde R(u,s)-\widetilde R(v,s)|\le C_T .
\end{equation}
The first estimate follows from the single-digit formula and the second from the global concatenation formula.

\section{Passing from words to laws}\label{laws}
For any invariant probability $\law$, let $b_n=\int \widetilde R_n(s)\,d\law$. By invariance, $|b_{n+k}-b_n-b_k|\le C_T$. Applying subadditivity to $b_n+C_T$ and superadditivity to $b_n-C_T$ gives
\begin{equation}\label{Blaw}
 \mathcal B_V(s,\law)=\lim_{n\to\infty}\frac{b_n}{n},\qquad
 \left|\mathcal B_V(s,\law)-\frac{b_k}{k}\right|\le C_T/k .
\end{equation}
For fixed $k$, $\widetilde R_k$ is a bounded continuous function of the first $k$ digits, continuous also in $V,s$. Joint continuity of its integral follows by restricting to finitely many $k$-cylinders carrying arbitrarily large mass along any weakly convergent sequence. Thus \eqref{Blaw} gives joint continuity and affinity in the law.

For a word $w=uv$, \eqref{linear} gives $|\widetilde R(uv,s)-\widetilde R(vu,s)|\le2C_T$. Averaging over cyclic shifts and applying \eqref{Blaw} at $k=|w|$ proves \eqref{per}. In particular
\begin{equation}\label{approx}
 \left|\frac{R_n(s)}n-\mathcal B_V(s,\law_{a_1\cdots a_n})-(1-s)m_n\right|
 \le 3C_T/n .
\end{equation}
Put $a^{(n)}=\overline{a_1\cdots a_n}$ and $d(a,b)=\sum_{j\ge1}2^{-j}\id_{\{a_j\ne b_j\}}$. The pair $S^i a,S^i a^{(n)}$ agrees through position $n-i$ for $0\le i<n$. Consequently
\[
 \frac1n\sum_{i=0}^{n-1}d(S^ia,S^ia^{(n)})
 \le\frac1n\sum_{i=0}^{n-1}2^{-(n-i)}=\frac{1-2^{-n}}n,\qquad
 \int x\,d\law_{a_1\cdots a_n}=\int x\,d\cE_n=m_n .
\]
Testing against bounded Lipschitz functions gives the same weak limits along every subsequence.

For $\law\in\mathfrak M$, \eqref{cent} is exactly $\lim_n n^{-1}\int R_n(s)\,d\law$. Convexity follows from the finite sums. By \eqref{mesh}, for $t>s\ge0$,
\begin{equation}\label{slope}
 R_n(t)-R_n(s)\le(t-s)(\log C-cn),\qquad
 \cP_V(t,\law)-\cP_V(s,\law)\le-c(t-s).
\end{equation}
At zero the count is at least $q_n$, which grows at least as fast as the Fibonacci numbers. At one, by Proposition~\ref{families} and the zero-measure theorem,
\[
 Z_n(1)\le 2\left|\bigcup_{B\in\cI_n} B\right|\le16,\qquad Z_n(1)\longrightarrow0
\]
for every digit string. Fatou's lemma applied to $\log16-R_n(1)$ gives $\int R_n(1)\,d\law\to-\infty$. Since $\widetilde R_n(1)=R_n(1)$, choose $k$ for which $b_k<-C_T$ in \eqref{Blaw}, with $T\ge1$. This gives $\mathcal B_V(1,\law)<0$ even for an invariant probability of infinite moment. In particular \eqref{cent} has the claimed unique zero, continuous by strict decrease. For a finite joint limit $b\ge\int x\,d\law$ by truncation, so the same assertions about sign and slope hold for \eqref{defect}.

\head{Finite-level roots}
Let $s_n$ solve $Z_n(s_n)=1$ for sufficiently large $n$. Such roots lie in $(0,1)$ eventually along each sequence by the preceding estimates. Equations \eqref{approx} and \eqref{slope} give
\begin{equation}\label{rootrate}
 |s_n-D_V(\law_{a_1\cdots a_n})|\le 3C_1/(cn).
\end{equation}
On every subsequence with bounded $m_n$ the periodic laws are tight. For each coordinate $j$ the mass of $a_j>M_j$ is at most $\sup m_n/\log(1+M_j)$ by invariance, and the sum of these bounds can be made arbitrarily small. On any joint convergent subsequence with finite $b$, \eqref{approx} gives locally uniform convergence to \eqref{defect} and hence convergence of the roots. If $m_n\to\infty$ along a subsequence, then \eqref{linear} gives $0\le1-s_n\le C/m_n$ there. Every subsequence has a further subsequence of one of these two kinds. This proves exactly the compact cluster description of Theorem~\ref{full} for $(s_n)$.

Under \eqref{UI}, all means are bounded and every finite joint limit has $b=\int x\,d\law$, by truncation. The cluster set is compact also in the moment topology since the periodic laws are uniformly integrable. Thus on the subsequences of Theorem~\ref{main} the limit is $\cP_V$. It remains to pass from these roots to the dimensions.

\section{The dimension argument}\label{dims}
Write $s_-=\liminf s_n$ and $s_+=\limsup s_n$. We give the dimension argument since overlap at small $V$ affects the use of a mass distribution on intervals. Every estimate on an individual path below is an estimate on the symbolic cylinder. From \eqref{slope}, for each fixed $s$,
\begin{equation}\label{growth}
 s<s_-\ \Longrightarrow\ \sum_{n\ge0} Z_n(s)^{-1}<\infty,\qquad
 s>s_+\ \Longrightarrow\ \sum_{n\ge0} Z_n(s)<\infty .
\end{equation}
The omitted initial terms in the comparison with the roots are finite. For $s>s_-$, a subsequence of the level covers has $Z_n(s)\to0$, so $\dH\Sigma_{\alpha,V}\le s_-$.

\head{Restricting to a prefix}
Fix any path $p$ of depth $d$ and write $X_p$ for the image of its infinite continuations. For $n\ge d+5$ the sum over paths beginning with $p$ satisfies
\begin{equation}\label{localZ}
 Z_{n,p}(s)\asymp_{p,a,V,s} Z_n(s).
\end{equation}
Indeed the type adjacency at each digit contains that at digit $1$, whose fifth power is positive. Choose a path from $p$ to each of the three types in the next five digits. These are fixed positive lengths. The resulting lower bound is a positive constant times $\sum_i F_i(a_{d+6}\cdots a_n)$. The sum over the entire fixed initial tree of depth $d+5$ is at most another constant times the same quantity. This proves \eqref{localZ}. Every open interval meeting the spectrum contains some $X_p$ by the mesh estimate.

\head{Hausdorff lower bound}
Let $0<s<s_-$. On the space of paths starting with $p$, give an $n$-cylinder mass $|B|^s/Z_{n,p}(s)$, extending its path arbitrarily. This space is compact by finite branching. Any weak limit along $n\to\infty$ gives a probability $\sigma_s$ with
\begin{equation}\label{mass}
 \sigma_s([e])\le C_p\frac{|B_e|^s}{Z_k(s)}
\end{equation}
for every prefix $e$ of depth $k\ge d$. Indeed its mass before passage to the limit is at most
\[
 C\frac{|B_e|^s Z(a_{k+1}\cdots a_n,s)}{Z_{n,p}(s)}
 \le C_p\frac{|B_e|^s}{Z_k(s)}
\]
by \eqref{condupper}, \eqref{localZ} and \eqref{basic}. The cylinders are clopen.

For an interval $J$ of length $r<|B_p|$, stop each path at its first interval of length at most $r$ after $p$. For parents of depth $k$ with length $>r$ meeting $J$, there are at most two per disjoint-interior family. Each has at most $2a_{k+1}+1$ children. Stopped children meeting $J$ are contained in the enlargement of $J$ by $r$ on both sides and have total length at most $6r$ at this depth. By concavity and \eqref{mass}, their combined cylinder mass is at most
\[
 \frac{C_p(1+a_{k+1})^{1-s}(6r)^s}{Z_{k+1}(s)}
 \le \frac{C'_p r^s}{Z_k(s)} .
\]
The sum over $k\ge d$ is finite by \eqref{growth}. The projected measure thus satisfies the Frostman estimate on every $J$, giving $\dH X_p\ge s_-$. The case $s_-=0$ is automatic.

\head{Upper box bound}
Use $N_r$ for the covering number by intervals of length $r$. If $s_+<s<1$, stop as above on the full tree. Stopping children of a parent $B$ of depth $k$ cost at most
\[
 C\min(1+a_{k+1},|B|/r)\le C(1+a_{k+1})^{1-s}(|B|/r)^s
\]
intervals, since $|B|>r$. Summation gives $N_r(\Sigma_{\alpha,V})\le C r^{-s}\sum_k Z_{k+1}(s)$ by \eqref{basic}. This proves the upper bound, with $s_+=1$ immediate.

\head{Lower bound for upper box dimension}
Suppose $\dB X_p<t<s<s_+$. In each of the two families, intervals at a fixed depth of length in $(r/2,r]$ containing a point of $X_p$ number at most $C N_r(X_p)$, by disjoint interiors. Thus
\[
 Z_{n,p}(s)\le C\sum_{2^{-j}\le 2C e^{-cn}} 2^{-j(s-t)}\longrightarrow0 .
\]
This contradicts \eqref{localZ} and \eqref{slope} along a subsequence on which $s_n$ stays above $s$ by a positive amount. Hence every open interval meeting the spectrum has intersection of upper box dimension $s_+$.

\head{Packing dimension}
Use the countable-cover characterization of packing dimension by upper box dimension. In a countable cover of a relatively open part of the spectrum, the closures of the covering sets still cover it and closure preserves upper box dimension. By Baire's theorem some closure contains a relatively open piece, of upper box dimension $s_+$. This proves the local packing formula. When the two roots agree, lower box dimension is squeezed between Hausdorff and upper box dimensions. Together with Section~\ref{laws} this proves Theorems~\ref{main} and \ref{full}, including \eqref{periodic} since a periodic digit string has its periodic law as its sole empirical limit.

\section{A scale formula for the lower box dimension}\label{box}
To compute the lower box dimension when empirical laws oscillate, we retain the order of the scales. For $L\to\infty$ let $r=e^{-L}$, $N=\lceil A L\rceil$ with $Ac>1$ in \eqref{mesh}.
\begin{prop}\label{scale}
For every digit sequence and fixed $V>0$,
\begin{equation}\label{boxeq}
 \log N_{e^{-L}}(\Sigma_{\alpha,V})
 = \max_{1\le n\le N}\ \min_{0\le s\le1}\{sL+R_n(s)\}
   +O_{A,V}(L^{4/5}) .
\end{equation}
One can replace $R_n(s)$ here by $n\mathcal B_V(s,\law_{a_1\cdots a_n})+(1-s)n m_n$. Dividing by $L$ and taking the lower limit gives $\db\Sigma_{\alpha,V}$, with the same value locally.
\end{prop}

\begin{proof}
Put $M_n(r)=\sum_{B\in\cI_n}\min(1,|B|/r)$. Each interval in a cover of the spectrum by intervals of length $r$ meets at most four level-$n$ bands longer than $r$. The shorter bands it meets have total length at most $6r$. As each band meets the spectrum, $M_n(r)\le10 N_r(\Sigma_{\alpha,V})$.

Conversely, stop at the first length $\le r$. For a parent $B$ longer than $r$ at level $k$, a single stopping child from state $\I$ costs one, charged to $M_k(r)$. From either other state, at least $c_1(1+a_{k+1})$ children going to $\I$ have length at least $c_2|B|/(1+a_{k+1})$ by \eqref{single}. Thus
\[
 \min(1+a_{k+1},|B|/r)
 \lesssim \sum_{B'\text{ child of }B}\min(1,|B'|/r).
\]
The left side bounds the cost of covering the stopping children up to a constant. All paths stop by $N$ for large $L$. Therefore
\begin{equation}\label{scale1}
 \log N_r(\Sigma_{\alpha,V})=\max_{1\le n\le N}\log M_n(r)+O(\log L).
\end{equation}
Here $M_0$ is absorbed by $M_1$ for small $r$. The same comparison works inside a fixed prefix $p$. Indeed at depth $d+5$ the representatives in \eqref{localZ} compare the relative lengths of all further extensions, and $\min(1,ct)\ge\min(1,c)\min(1,t)$ for $c,t\ge0$. This gives $M_{n,p}\asymp_{p,a,V}M_n$ for $n\ge d+5$. The finitely many earlier levels cost a bounded amount.

For every $s\in[0,1]$, $\min(1,t)\le t^s$, giving $\log M_n(e^{-L})\le sL+R_n(s)$. We prove the reverse estimate uniformly up to $O(L^{4/5})$.

\head{A product of restricted sums}
Take $m=\lceil L^{1/5}\rceil\ge3$. Split $a_1\cdots a_n$ into $K$ consecutive blocks of lengths between $m$ and $2m$, or just one unrestricted block if $n<2m$. Thus $K\le1+n/m$. If $K>1$, fix a state at each cut using the following rule.
\[
 \begin{array}{c|c}
 \text{condition}&\text{state}\\ \hline
 \text{first digit to the right is }1&\I\\
 \text{first digit to the right is at least }2,\ \text{left digit is }1&\II\\
 \text{both neighboring digits are at least }2&\III .
 \end{array}
\]
Use both roots at the start and require final state $\I$ if $K>1$.
For each block $w_j$ use the fixed representative of its incoming state from \eqref{backward} (both roots at the first block), and let $r_e$ denote its relative lengths, dividing the first lengths by $4$ too. With the specified endpoints, set $G_j(s)=\sum_e r_e^s$. Then
\begin{equation}\label{restrict}
 G_j(s)\asymp Z(w_j,s)\qquad (0\le s\le T,\ T<\infty\text{ fixed}).
\end{equation}
Indeed, starting from $\II$, or from $\III$ at a digit at least $2$, the first digit gives comparable weights $\asymp b(a)$ to states $\I$ and $\III$. Starting from $\I$ at digit $1$, the first transition has ratio one, reducing to the preceding case on the next digit. At least one digit remains. By common-segment distortion the remainder can be evaluated from the two free roots. At its end, $\I$ has comparable mass by \eqref{balance}. So does $\II$ if the last digit is $1$, and $\III$ if the last digit is at least $2$, by \eqref{forward}. This proves \eqref{restrict} by \eqref{basic}. The first block starts with the two roots already.

Any choice of one allowed path per block concatenates injectively. With $X_j=-\log r_e$ and $X=\sum_jX_j$,
\[
 \log |B|=\log4-X+O_V(K),\qquad
 \sum_j\log G_j(s)=R_n(s)+O_V(K)
\]
by Lemma~\ref{distortion} and \eqref{basic}.

\head{Independent sampling}
Let $\eps=L^{-1/5}$ and choose $s\in[\eps,1]$ minimizing $sL+\sum_j\log G_j(s)$. Independently in each block choose $e$ with probability $r_e^s/G_j(s)$. Write $A_j=\sum_{i\in w_j}\log(1+a_i)$, summing by position. For $t=\pm\eps/2$ one has $\eps/2\le s-t\le3/2$. With $T=2$, \eqref{linear} and \eqref{restrict} give
\[
 \log G_j(u)=(1-u)A_j+O_V(m)\qquad(0\le u\le 2).
\]
In particular the terms involving the possibly large $A_j$ cancel in
\[
 \log \E e^{t(X_j-A_j)}
 =-tA_j+\log G_j(s-t)-\log G_j(s)\le C_Vm .
\]
For $u_0=2(C_V m+\log 2)/\eps$, the two exponential bounds imply
\begin{align*}
 \Pr(|X_j-A_j|>u)&\le e^{-\eps(u-u_0)/2}\quad(u\ge u_0),\\
 \operatorname{Var}X_j&\le \E (X_j-A_j)^2
 \le u_0^2+2\int_{u_0}^\infty u e^{-\eps(u-u_0)/2}\,du\\
 &=u_0^2+4u_0/\eps+8/\eps^2\le C'_Vm^2/\eps^2 .
\end{align*}

Since $\operatorname{Var} X=\sum_j\operatorname{Var}X_j$, Chebyshev's inequality gives, with probability at least $1/2$,
\[
 |X-\E X|\le C''_V\sqrt K\,m/\eps=O_{A,V}(L^{4/5}).
\]
The derivative of the minimized function is $L-\E X$. In the interior $\E X=L$. At the left endpoint $\E X\le L$ and at the right endpoint $\E X\ge L$. Hence on the preceding event, using $X\ge0$,
\[
 s(L-X)_+ +(1-s)(X-L)_+ \le \eps L+O_{A,V}(L^{4/5}).
\]
The sum over the selected paths is bounded below by
\[
 M_n(e^{-L})\ \ge\
 e^{sL-O_V(K)}\prod_j G_j(s)\,
 \E\exp\big\{-s(L-X)_+-(1-s)(X-L)_+\big\}.
\]
Taking logs proves the lower bound by $\min_{0\le t\le1}(tL+R_n(t))-O_{A,V}(L^{4/5})$. Together with \eqref{scale1} this proves \eqref{boxeq}. The replacement follows from \eqref{approx}.
\end{proof}

\section{Two further consequences}\label{further}
\subsection{Dependence on the coupling}
\begin{prop}\label{lip}
Each of the four dimensions is locally Lipschitz in $V>0$, uniformly in the irrational frequency.
\end{prop}
\begin{proof}
Use a compact coupling interval $J\subset(0,\infty)$. At fixed neighbors,
$|\partial_V\beta(t,\theta)|\le C_J\sin\theta$ from \eqref{beta}. Lemma~\ref{angle} then gives for the solution of \eqref{boundary} at fixed terminal value
\[
 \max_i|\partial_V\theta_i|\le C_J/(1-\max_J\kappa).
\]
Differentiability follows by the finite-dimensional implicit function theorem. The logarithmic sine bound in Lemma~\ref{distortion}, including the direct $V$-derivative by the same estimate, gives $\sup_{0\le i<m}|\partial_V\log\sin\theta_i|\le C_J$. The pivot recursion has contraction factor at most $\max_J(\kappa/\rho_*)^2$ and the other terms have uniformly bounded derivatives. Hence $|\partial_V\log b_i|\le C_J$. Integrating the pointwise ratio estimate for \eqref{weight} gives
\[
 |\log |B(V')|-\log |B(V)||\le C_J m |V'-V|
 \le C'_J |V'-V|\log(C''_J/|B(V)|)
\]
by \eqref{mesh}, with $m$ the number of elementary steps, even on a long $\I\to\II$ transition. With $\delta=C'_J|V'-V|<1/2$ this bounds $|B(V')|$ from above by $(C''_J)^\delta |B(V)|^{1-\delta}$. Thus
$R_n(V',s)\le R_n(V,(1-\delta)s)+s\delta\log C''_J$.
Using \eqref{slope} at sufficiently large $n$ gives
$s_n(V')\le (s_n(V)+O_J(1/n))/(1-\delta)$.
The two limiting roots therefore have the asserted regularity in both directions.

For lower box dimension set $L'=(L+\delta\log C''_J)/(1-\delta)$. At every parent with $|B(V')|e^L>1$,
\[
 1< |B(V')|e^L\le (|B(V)|e^{L'})^{1-\delta}\le |B(V)|e^{L'} .
\]
The parent cost in the proof of \eqref{scale1} at $(V',L)$ is thus bounded by a constant times its cost at $(V,L')$. For state $\I$ charge one to $M_k(V,e^{-L'})$, and otherwise charge to $M_{k+1}(V,e^{-L'})$ via the middle labels. The children need not stop simultaneously at the two parameters. This gives
$N_{e^{-L}}(V')\le C_J(1+L)N_{e^{-L'}}(V)$.
Taking lower limits and reversing the parameters finishes the proof.
\end{proof}

\subsection{A strict bound from the overlap of two distributions}
For a law of finite logarithmic moment define
\[
 \ell=\cP_V(0,\law)>0,\qquad \tau=-\cP_V(1,\law)>0,\qquad
 s_0=\frac{\ell}{\ell+\tau}.
\]
In fact $\ell=\lim_n n^{-1}\int\log q_n\,d\law$ is independent of $V$. The counts in Proposition~\ref{families} give $q_n\le Z_n(0)\le 3q_n$.
The chord inequality gives $D_V(\law)\le s_0$. To see the loss below the chord, let $p_s(e)=|B_e|^s/Z_n(s)$ on the finite path set. Then
\begin{equation}\label{overlap}
 Z_n(s)=Z_n(0)^{1-s}Z_n(1)^s\sum_e p_0(e)^{1-s}p_1(e)^s.
\end{equation}
These are finite distributions, with no assertion that $p_1$ is an operator spectral measure.

\begin{prop}\label{strict}
If the first digit has unbounded essential range, or if $V\ge24$, the function $\cP_V(\cdot,\law)$ is strictly convex on $[0,\infty)$. In particular $D_V(\law)<s_0$. The same strict convexity holds for the finite-defect pressure \eqref{defect}.
\end{prop}

\head{Sufficient finite configuration}
Fix $0\le s<t<\infty$ and $0<\xi<1$. Use $K\ge1$ for the relative length comparison in Lemma~\ref{distortion}. It suffices to find one fixed digit block $w$ of positive $\law$-probability such that from every incoming state to every outgoing state there are two paths with relative length ratio at least $H$, uniformly in the past, where $H^{t-s}>2K^{s+t}$.

Indeed, in a finite word ending at depth $n$, condition the probabilities $p_r$ for $r=s,t$ on the whole past $p$ before this block and on its outgoing state. Their conditional probabilities $u_r(e)$ of the internal path $e$ are proportional to
\[
 |B_{pe}|^r\sum_y (|B_{pey}|/|B_{pe}|)^r .
\]
The same future paths $y$ are available for a fixed exit. The ratio of the two future sums for any pair of internal paths lies in $[K^{-r},K^r]$. The two paths in the configuration have ratios of conditional odds differing by a factor at least $H^{t-s}/K^{s+t}>2$. All conditional entries are bounded below by a positive constant by finiteness of $w$ and Lemma~\ref{distortion}. Compactness and the equality case of H\"older give
$\sum_e u_s(e)^{1-\xi}u_t(e)^\xi\le1-\eta$ with $\eta>0$ independent of the past and of the remaining word. Summing over exits costs at most one by H\"older. Applying this successively from the last selected block to the first by conditional probability factorization, with cost at most one in the intervening segments, gives
\[
 R_n((1-\xi)s+\xi t)\le (1-\xi)R_n(s)+\xi R_n(t)+k\log(1-\eta)
\]
whenever there are $k$ disjoint occurrences. Greedy selection gives at least the number of occurrences divided by $|w|$. Integration and division by $n$ give a strict loss of at least $\law[w]|\log(1-\eta)|/|w|$ in the limit.

\head{An essentially unbounded first digit}
Choose a sufficiently large digit $a$ of positive probability. By invariance, some block consisting of five digits, $a$, and five more digits has positive probability. The first five connect any entrance to $\II$. Compare the $\II\to\I$ choices $l=1$ and $l=\lfloor(a+2)/2\rfloor$. Their length ratio in the favorable direction is at least $c_V a^2$ by \eqref{single}. The same final five steps connect both to any exit, costing at most the factor $K$. This proves the configuration for every $V>0$ in this case.

\head{A length-ratio estimate for $V\ge24$}
We include the finite calculation when $a_1$ is essentially bounded. It is inspired by the long and short paths of Cao--Yu \cite[Section 6]{CY}. Write $L_0=4V/9$, $U_0=9V/16$, $\theta_0^*=l\pi/q$ at a given step. We claim
\begin{equation}\label{sharpstep}
 \frac{\sin^2\theta_0^*}{qU_0}\le b_i\le\frac{\sin^2\theta_0^*}{q L_0}.
\end{equation}
Indeed $|\beta(t,\theta)|\le\arctan(2\sin\theta/V)\le 2\sin\theta/V$.
Put $d=4/(qV)$ and $C_0=|\cos\theta_0^*|$. Then $|\theta-\theta_0^*|\le d\sin\theta$ and
\[
 \left|\frac{\sin\theta_0^*}{\sin\theta}-1\right|\le d(C_0+d),
 \qquad |\rho_i/q-1|\le d(C_0+d+1/V).
\]
The second estimate uses $|\beta_\theta|\le 2|\cos\theta|/V$ and $w^2/\rho_{i-1}\le4/V^2$. For $q=2,3,4,\ge5$ use $C_0\le0,1/2,3/4,1$ respectively. Both errors are below $1/27$. Since $1\le S_{i,i+1}/V\le\sqrt{145/144}$, the ratio of $1/b_i$ to $Vq/(2\sin^2\theta_0^*)$ lies between $(26/27)^3>8/9$ and $(28/27)^3\sqrt{145/144}<9/8$. This proves \eqref{sharpstep}.

Use central labels $l=\lfloor q/2\rfloor$ for the long path and $l=1$ for the short path. Put $X=4U_0$, $Y=4L_0$, $r=Y/X=64/81$. For a word starting with a digit at least $2$, split into blocks $a1^m$ with $a\ge2$, $m\ge0$. State numbers in strings below are the states \emph{reached} at the successive digits. The long path starts the word in state $3$ and each block in $i\in\{2,3\}$. The short path starts the word in state $1$ and each block in $j\in\{1,2\}$. Weight the long block product of \eqref{sharpstep} by $h_{\rm end}/h_{\rm start}$, $h_2=1,h_3=2$, and the short block product by $k_{\rm start}/k_{\rm end}$, $k_1=1,k_2=2$. The weights telescope.

For $c_q=\sin^2(\lfloor q/2\rfloor\pi/q)/q$ and $g_q=\sin^2(\pi/q)/q$ one has
\[
 c_a\ge3/(4a),\quad c_{a+1}\ge1/(2a),\quad
 2g_{a+1}\le1/a,\quad 2g_{a+2}\le1/(2a).
\]
The first two follow by parity, and the last two by checking $a=2,3$ and using $\sin x\le x$ for $a\ge4$. Also $(2L_0)^{1-a}\le 1/(aL_0)$.
For $m=0$ the long path goes to $3$. For $m>0$ it goes to $1$ and then follows $2121\ldots$ for $m$ digits, changing the last $1$ to $3$ if $m$ is even. The weighted lower bound is $A_m/(4aU_0)$ where
\[
 A_0=3,\qquad A_m=X^{-\lfloor m/2\rfloor}
 \begin{cases}1&m\text{ odd},\\4&m\text{ even}\end{cases}
 \quad (m>0).
\]
Indeed the move at $a$ to $1$ costs at least $1/(4aU_0)$ after division by $h_i$. On digit $1$ the moves $12,21,23$ have lower factors $1,1/X,2/X$.

For $m=3d+b$ put $C=231$. The short path is given by the table
\[
 \begin{array}{c|cc|c}
 b& j=1& j=2& F_m/(4/Y^2)^d\\ \hline
 0&2121\, C^{d-1}\ (d\ge1),\quad 2\ (d=0)&1\, C^d&1/2\\
 1&21\, C^d&31\, C^d&2/Y\\
 2&231\, C^d&121\, C^d&1/(2Y)
 \end{array}
\]
and its weighted upper bound is $F_m/(aL_0)$. To verify the entries, at digit $a$ the moves $12,23,21$ after multiplication by $k_j$ have upper bounds $1,1,1/2$ in units of $1/(aL_0)$. At digit $1$ the moves $12,21,23,31$ have upper factors $1,1/Y,2/Y,2/Y$. Use $4/Y^2\le1/(2Y)$ for $b=2,j=1$. Each appended $231$ from state $1$ thus contributes $4/Y^2$.

The ratios $r A_m/(4F_m)$ for $m=0,\ldots,6$ are
\[
 3r/2,\quad rY/8,\quad 2r^2,\quad r^2Y/8,\quad
 r^3Y/8,\quad r^3Y/8,\quad r^4Y/8.
\]
Each is greater than one. Increasing $m\ge1$ by six multiplies the ratio by $r^3Y/16>1$. Hence the whole length ratio grows at least as $c_0 e^{c_1 n}$ with the word length $n$, since the endpoint weights cost at most a factor four. This comparison uses pointwise products in \eqref{weight}, integrated over a terminal interval of length four. For a word $1^{6d}$ compare $(21)^{3d}$ from state $1$ with $(123)^{2d}$ from state $3$. The ratio per six digits is at least $r^3Y/16$.

For bounded essential range, if there is a digit at least two of positive probability, take a sufficiently long positive-probability word beginning with such a digit. Otherwise take the pure-one word. By invariance it has a positive-probability extension by five digits at each end. These five-digit connections cost a bounded factor depending only on $V$ and the digit bound, uniformly in the past, by Lemma~\ref{distortion}. The central ratio estimate applies also after an incoming connection, by the same lemma. This gives the required configuration and proves Proposition~\ref{strict}. The correction in \eqref{defect} is affine in $s$ and does not affect strict convexity. \hfill$\square$

\clearpage
\section{What transfers from the statistical pressure argument}\label{scope}
The question, the empirical-law notation and the paired example in Section~\ref{statements} come from the working manuscript on statistical pressure for the critical almost Mathieu operator (24 December 2026, version 2). Here the continued fraction determines both the changes of scale and a labeled family of trace intervals.

\head{The finite quantity}
The analogue of the log partition sum $R_n(s)$ in that manuscript is
\[
 R_n(s)=\log\sum_{B\in\cI_n}|B|^s .
\]
It can be computed without first reconstructing lengths from two measures. Integration of \eqref{weight} supplies the lengths, and the state balances in Section~\ref{concat} give the two-sided product estimate for the entire sum. They also give the one-sided conditional estimate needed to put a measure on paths. A uniform lower estimate for one specified parent would fail by \eqref{long}.

\head{Which statistics survive}
Here the complete contribution of a large digit up to a bounded error in the log sum is $(1-s)\log(1+a)$. The remaining sum $\widetilde R_n$ has a uniform linear bound and a bounded error at a cut. This gives the periodic-law approximation \eqref{approx} and explains the exact correction in \eqref{defect}. In particular, for two laws $\law_0,\law_1\in\mathfrak M$ with $D_V(\law_0)<d<D_V(\law_1)$, the unique mixture of dimension $d$ has weight
\[
 t=\frac{-\cP_V(d,\law_0)}{\cP_V(d,\law_1)-\cP_V(d,\law_0)}
\]
on the second law, by affinity and strict decrease. This relation concerns the pressure per digit.

\head{What replaces the threshold at one half}
At zero the log count grows at rate $\ell$. At one the total length decays at rate $\tau$ for a fixed finite-moment law. The overlap in \eqref{overlap} measures the strict loss below the line between these two values. The resulting upper bound is $\ell/(\ell+\tau)$, which depends on the coupling and the law. Appendix~\ref{small} explains why a uniform upper bound of one half would be false.

\head{Dependencies and limitations}
The main statistical and dimension theorems use Sections~\ref{angles}--\ref{dims} only. Sections~\ref{box}--\ref{further} and the four appendices are additional. Appendix~\ref{analytic} studies real analyticity of the dimension for fixed statistics. Appendix~\ref{cross} gives a proposed construction for the two crossing and regularity conjectures in \cite{KL}. Appendix~\ref{dos} identifies the path law of the density of states and relates its dimension to the slope of the pressure at zero. Appendix~\ref{small} uses the path counts and the angular recurrence at small coupling. The strict convexity assertion above leaves open possible isolated exceptions for each bounded-support law at $0<V<24$. There is no assertion of equality of the two box dimensions for all frequencies.

\head{Finite tests}
The finite check supplied with this note compares the angle parameterization to direct diagonalization of cyclic Schr\"odinger matrices with Bloch multiplier of real part $t/2$. It checks $127$ words and $7$ positive couplings, including $0.001$, at $t=-2,-1.17,0,1.34,2$. The maximum absolute error over $106\,540$ roots was below $1.3\cdot10^{-13}$. This checks conventions and small examples only. The argument for all words uses the polynomial degree and continuation in Proposition~\ref{families}.

\clearpage
\appendix
\section{Analyticity for a fixed law}\label{analytic}
This appendix studies the spectrum dimension part of the regularity question in \cite[Section 1.4]{CQ}. The earlier dimension arguments do not depend on it.

\begin{prop}\label{realan}
For every invariant probability $\law$, $\mathcal B_V(s,\law)$ is jointly real analytic for $V,s>0$. For $\law\in\mathfrak M$, each finite-defect root in \eqref{defect}, including $D_V(\law)$, is real analytic in $V>0$.
\end{prop}
Even an individual transition may cost order $a$ in the logarithm. We isolate those transitions before applying a contraction argument on functions of the past.

\subsection{Analytic weights on finite histories}
A history $p$ is a finite path with its base digits, starting at either root. The two empty histories are distinguished by their types. Let $J(p)$ be \eqref{weight} with final value $v_m=0$, and $J=1$ on empty histories. For an edge $e$ at a single digit (possibly many elementary steps) put
\[
 g(p,e)=\log J(pe)-\log J(p),\qquad
 H_e=\begin{cases}
 -(a-1)\asinh(V/2)&\I\to\II,\\
 \log(\sin^2(l\pi/q)/q)&\text{otherwise}.
 \end{cases}
\]
Fix a real $V_0>0$. On a uniform complex neighborhood of $V_0$ the continued logarithms satisfy, for some $\theta_*\in(0,1)$,
\begin{equation}\label{past}
 |g(p,e)-H_e|\le C,\qquad |g(p,e)-g(p',e)|\le C\theta_*^k
\end{equation}
when the histories have the same final state and share $k$ final digit edges (including labels and base digits).

\begin{proof}[Verification of \eqref{past}]
Divide \eqref{phase} by $q$. Its dependence on $q,l$ is through $(q^{-1},l/q)$ in a compact closure. At every limiting real solution the central derivative is at least $1-1/\pi$, including the limits $1/q=0$. In \eqref{beta} the arcsine argument is uniformly inside $(-1,1)$ at real data. Compactness and the analytic implicit function theorem give uniform holomorphic branches near the real angle squares. They agree on overlaps by real uniqueness. The sum of absolute neighboring derivatives is bounded by a number $\eta<1$ on slightly smaller tubes. These estimates apply when the outside angles are $0$ or $\pi$. The simultaneous update of \eqref{boundary} preserves a closed tube about the real cube. For tube radius $d$ the distance to the cube is at most $\eta d+C|V-V_0|$. Shrinking the parameter disc gives a uniformly contracting holomorphic fixed point for every path.

At the root of the single equation, the derivatives of $\log\sin f$ in both neighbors and $V$ are uniformly bounded. In each case the partial derivative of the implicit equation at fixed central angle has a factor $\sin f$ times a uniformly bounded analytic function. This cancels the possible pole of $\cot f$. For finite $q$, a zero of $\sin f$ would force $q f=l\pi$ at $f=0$ or $\pi$, which is impossible. For uniformity near the two limiting corners write $d=1/q$ and $y=l\pi/q$. In the equation $f+d(\beta(\psi,f)+\sigma\beta(\phi,f))=y$, the solution at $d=0$ is $f=y$. Near $(d,y)=(0,0),(0,\pi)$ it satisfies $f(d,0)=0$ and $f(d,\pi)=\pi$, respectively. Thus $\sin f/\sin y$ extends by analytic division there and equals one at $d=0$. Away from those corners the compact closure of the allowed data has $\sin y$ bounded below. Hence the logarithms relative to $\sin(l\pi/q)$ have uniform bounds.

For the pivots, use superscript $0$ for the real solution at $V_0$ and evaluate $\kappa,\rho_*$ there. Put
\[
 b=\frac{\rho_*-\kappa}{4}>0,\qquad
 \eta_1=\left(\frac{\kappa+b}{\rho_*-b}\right)^2<1 .
\]
Let $h$ be the maximum of $|V-V_0|$ and the sup norm of the change in the angles. On a fixed smaller tube the derivatives of $D_i-q_i^{\rm step}$ and $w=w_{i-1,i}$ are bounded, so $|D_i-D_i^0|\le C_D h$ and $|w-w^0|\le C_w h$. If $C_w h\le b$ and $|\rho_{i-1}-\rho_{i-1}^0|\le b$, then \eqref{rho} gives
\begin{align*}
 |\rho_i-\rho_i^0|
 &\le C_D h+\frac{|w^2-(w^0)^2|}{|\rho_{i-1}^0|}
 +\frac{|w|^2|\rho_{i-1}-\rho_{i-1}^0|}
 {|\rho_{i-1}\rho_{i-1}^0|}\\
 &\le C_0h+\eta_1|\rho_{i-1}-\rho_{i-1}^0|,\qquad
 C_0=C_D+(2\kappa+b)C_w/\rho_* .
\end{align*}
The fixed point estimate gives $h\le C_1|V-V_0|/(1-\eta)$ with $C_1\ge1$. Within the initial tube require
\[
 |V-V_0|\le\frac{(1-\eta)b}{C_1}
 \min\left\{\frac1{1+C_w},\frac{1-\eta_1}{1+C_0}\right\}.
\]
Starting with $\rho_0=D_0$, induction gives $|\rho_i-\rho_i^0|\le b$ for every $i$, independently of the length of the path. In particular $\Re\rho_i\ge\rho_*-b>0$ and the derivative in the preceding pivot has modulus at most $\eta_1$. Thus the logarithms of $b_i$ after subtracting $\log(\sin^2(l_i\pi/q_i^{\rm step})/q_i^{\rm step})$ have uniform bounds and the local difference estimates of Lemma~\ref{distortion} still hold.

For clarity, on two copies of an elementary segment of length $m$, the effect of changing the left exterior data only, at position $i=0,\ldots,m-1$, is $O(\eta^i)$ in the angles. Indeed, iterating the local contraction $i$ times cannot use any data beyond that boundary. For a change on the right only the bound is $O(\eta^{m-1-i})$. In general insert the solution with mixed boundaries. Convolution with the pivot recurrence preserves these estimates after replacing $\eta$ by a larger number $\eta_2<1$ exceeding $\eta_1$. Thus changes of $\log b_i$ have bounds $C\eta_2^i$ from the left and $C\eta_2^{m-1-i}$ from the right. This includes the incoming pivot, with a bounded correction at $i=0$.

Appending $e$ changes the logarithmic sum on the old segment by $O(1)$ from the right. On the new segment use the single-step estimate or the constant comparison in \eqref{long}, valid also on the complex tube, to get $H_e+O(1)$. For two histories with $r$ common final elementary steps, compare the changes in their old segments. The portions before the last $\lfloor r/2\rfloor$ steps change by $O(\eta_2^{\lfloor r/2\rfloor})$ in total. On the remaining portions compare the two histories to each other both before and after appending the edge, now with a change from the left alone. This costs $O(\eta_2^{\lfloor r/2\rfloor})$, including all new steps. Since $r\ge\lfloor k/2\rfloor$, this proves \eqref{past}.
\end{proof}

\subsection{Removing small forced factors}
For $V_0,s_*>0$ take a polydisc about $(V_0,s_*)$ where $\Re s>0$ and $\Re(s\asinh(V/2))>0$. For a residual word $aw$ put
\begin{align*}
 d_1(aw)&=(1+a)^{s-1}\exp(-s(a-1)\asinh(V/2)),\qquad d_2(aw)=1,\\
 d_3(aw)&=\begin{cases} d_1(w)&a=1,\\1&a\ge2,\end{cases}
 \qquad d_i(\varnothing)=1 .
\end{align*}
For histories of terminal type $i$ define
\begin{equation}\label{operator}
 (\mathcal L_{a|w}f)(p)
 =\sum_{e:i\to j}(1+a)^{s-1}\exp(sg(p,e))
       \frac{d_j(w)}{d_i(aw)} f(pe).
\end{equation}
The sum uses all edges at $a$. Products $\mathcal L_{u|w}$ read $u$ from left to right with the unprocessed suffix included in each right context, so that
$\mathcal L_{uv|w}=\mathcal L_{u|vw}\mathcal L_{v|w}$. Write $\mathcal L_u=\mathcal L_{u|\varnothing}$.

Give histories of different final types distance one. Distinct histories of the same final type have distance $\theta_*^k$ for their maximal common terminal string of $k$ edges. On the complex Banach space of bounded Lipschitz functions, the operators \eqref{operator} are holomorphic with uniformly bounded norms. Indeed on $\I\to\II$ the small factor cancels exactly. On $\III$ at $a=1$ the only edge goes to $\I$ and $d_1(w)$ cancels. Every remaining row has denominator one. For a family with $q$ as in \eqref{edges} the absolute majorant per edge is
\[
 C(1+a)^{\Re s-1}q^{-\Re s}\sin^{2\Re s}(l\pi/q)\le C'/q .
\]
By \eqref{past} the same majorants times the history distance bound the differences of weights. Matched extensions reduce the distance by $\theta_*$. Uniform Cauchy estimates on a smaller polydisc give the asserted operator holomorphy.

At the real central pair the positive functions $\mathcal L_u1$ have uniformly bounded ratios, and their logarithms have uniformly bounded Lipschitz seminorm. To see the ratio bound, telescope \eqref{operator}. Up to the common factor $\prod_{a\in u}(1+a)^{s-1}$ the values are comparable to $F_i(u)/d_i(u)$ by distortion. For $\I$ use \eqref{long} and $F_2(w)\asymp Z(w,s)$. For $\III$ at $a=1$ use $F_3(1w)\asymp F_1(w)$. In all cases $F_i(u)/d_i(u)\asymp Z(u,s)$. At histories of the same type \eqref{past} bounds the log ratio of each matched term by a constant times the initial distance, by a geometric sum. Thus
\[
 h_u(p)=\log((\mathcal L_u1)(p))-\log((\mathcal L_u1)(p_*))
\]
is uniformly bounded in Lipschitz norm, for a fixed reference history $p_*$ of type $\II$.

\subsection{Uniform contraction after normalization}
On functions vanishing at $p_*$ use
\[
 \|v\|_\eps=\operatorname{osc}(v)+\eps\,\operatorname{Lip}_0(v),
\]
where oscillation is the supremum of absolute differences and the second seminorm compares only histories of equal final type. This is equivalent to the usual Lipschitz norm. For $|u|=M\ge5$, consider
\[
 \mathcal T_{u|w}(h)=\log(\mathcal L_{u|w} e^h)
 -\log((\mathcal L_{u|w} e^h)(p_*)).
\]
At real parameters $\mathcal T_{u|w}(h_w)=h_{uw}$. At $h_w$ the derivative is the conditional expectation of $v(pe)$ given the incoming history $p$, minus the same expectation at $p_*$. Here $e$ is a whole path over $u$, with probabilities proportional to its product of weights times $e^{h_w(pe)}$.

Write $u=u_1\cdots u_M$, $r=u_6\cdots u_Mw$. At cut five prescribe the state $j$ by the rule of Section~\ref{box}, using $\I$ when $r$ is empty. If $r$ starts with $1$, then $j=\I$ and $d_1(r)=2^{s_*-1}$. Otherwise $d_j(r)=1$. We show that the probability of this state is bounded below independently of the incoming history.

A forced entrance from $\I$ goes to $\II$, and one from $\III$ at digit $1$ goes to $\I$. Their normalized weights are bounded above and below by \eqref{past} and \eqref{operator}. Thus the first digit with both target families occurs at some $t\le3$. Put $v=u_{t+1}\cdots u_5$, so $2\le |v|\le4$. On digit $u_t$ the incoming denominator is one. Before multiplication by $d_i(vr)$, the total weight of edges to each $i\in\{\I,\III\}$ is comparable to one by summing over the middle half of the labels for the lower bound and all labels for the upper bound.

Let $z_{i,j}(v)$ denote the sum of $|B|^{s_*}$ over paths on $v$ from root $i$ to $j$, and set $z_j(v)=z_{1,j}(v)+z_{3,j}(v)$. For each entrance to $i$, the factor $d_i(vr)$ cancels the next denominator in \eqref{operator}. The remaining ratios of $d$ telescope to $d_j(r)$. By Lemma~\ref{distortion}, the sum of the relative derivative powers over the continuations to $j$ is comparable to $4^{-s_*}z_{i,j}(v)$, including when this sum is zero. The factor $4$ is the length of a root interval. Hence the total weight through the first five digits ending at $j$ is comparable to
\[
 d_j(r)\left(\prod_{b\in v}(1+b)^{s_*-1}\right)4^{-s_*}z_j(v) .
\]
For $j=\I$, \eqref{balance} gives $z_1(v)\asymp Z(v,s_*)$. If $j=\II$, then $v=v'1$, so \eqref{forward} gives $z_2(v)=z_1(v')\asymp Z(v',s_*)\asymp Z(v,s_*)$ by \eqref{basic}. If $j=\III$, the last digit is at least two, so $z_3(v)\asymp z_1(v)$ by \eqref{forward}. In each case the displayed weight is comparable to one since $|\widetilde R(v,s_*)|\le5C_T$ by \eqref{linear} with $T\ge s_*$. This also treats $|v|=2$ directly.

The total five-step weight is bounded above by the uniform operator bound. Summing over the remaining paths inserts a terminal factor proportional to $e^{h_r}$, of bounded ratio. Thus the two laws assign at least some $c>0$ to $j$. Couple their states with mass at least $c$ on $(j,j)$. Given any two prefixes ending there, the same remaining paths are admissible. For each such path the absolute difference of its two log weights, including the terminal factor $e^{h_w}$, is at most
\[
 H=s_* C\sum_{k\ge0}\theta_*^k+\operatorname{osc}(h_w)
\]
by \eqref{past}, since all the factors $d$ on the common continuation coincide. Normalization bounds the ratio of conditional probabilities between $e^{-2H}$ and $e^{2H}$. The sum of their pointwise minima is at least $e^{-2H}$. Coupling this mass identically matches the last $M-5$ edges with probability at least $\delta=c\exp(-2\sup_w H)>0$, also for the empty continuation.

For the derivative $D\mathcal T$ at this real point it follows, for complex-valued $v$, that
\begin{align*}
 \operatorname{osc}(D\mathcal T v)
 &\le(1-\delta)\operatorname{osc}(v)+\theta_*^{M-5}\operatorname{Lip}_0(v),\\
 \operatorname{Lip}_0(D\mathcal T v)
 &\le C\operatorname{osc}(v)+\theta_*^M\operatorname{Lip}_0(v).
\end{align*}
For the second line, when two input histories of the same type are at distance $b$, the log ratio of matched probabilities is $O(b)$ by \eqref{past} and the Lipschitz bound on $h_w$. Their total variation distance is $O(b)$, and identical extensions lead to distance $\theta_*^M b$. Choose $\eps$ small and then $M$ large so that the norm of the derivative is uniformly below one.

\subsection{A complex neighborhood independent of the word}
For this fixed $M$, each real row sum in \eqref{operator} lies between two positive constants. For an unforced row, choose the target $\I$ if the next digit is $1$ and $\III$ otherwise, with either target allowed at the end. Thus $\mathcal L_{u|w} e^{h_w}$ is uniformly separated from zero for $|u|\le M$ at the real point. The bounded operator estimates and the elementary Banach algebra estimates for exponentiation and the logarithm give common complex neighborhoods of the parameter and of each $h_w$ in which the normalized log maps are holomorphic with uniformly bounded first and second derivatives. In fact the images before taking logs stay in a fixed right half-plane, with uniformly bounded Lipschitz norms and reciprocals. After shrinking the neighborhoods the $M$-step derivative norm remains bounded by $\gamma<1$.

Starting from the rightmost incomplete block with terminal function $1$, iterate the normalized maps toward the left. For $z=(V,s)$ and $z_0=(V_0,s_*)$ the error at a complete block satisfies
\[
 \|h_{uw}(z)-h_{uw}(z_0)\|_\eps
 \le\gamma\|h_w(z)-h_w(z_0)\|_\eps+C_M|z-z_0|.
\]
The initial error is $O_M(|z-z_0|)$. A sufficiently small fixed polydisc therefore works for all words. The subtracted scalar logs are bounded per block. For the two empty histories $p_1,p_3$, the remaining factor
\[
 d_1(u)\exp h_u(p_1)+d_3(u)\exp h_u(p_3)
\]
is bounded away from zero at the real point, since either the first digit is $1$ or $d_3(u)=1$. It admits a uniformly bounded logarithm after another uniform reduction of the polydisc. By telescoping, the scalar logs plus this last log give a holomorphic continuation of
\[
 \widehat R(u,s)=\log\sum_{p\text{ over }u}J(p)^s
                  +(s-1)\sum_{a\in u}\log(1+a)
\]
bounded by $C(1+|u|)$. No assertion about the complex zeros of the original sums of band lengths is needed.

For real parameters, $|\widehat R-\widetilde R|\le C$ by \eqref{weight} and Lemma~\ref{distortion}. The functions $n^{-1}\int\widehat R_n\,d\law$ are holomorphic and locally bounded with bounds independent of the law, by absolute summation over cylinders. They converge on the real rectangle to $\mathcal B_V(s,\law)$ by \eqref{Blaw}. Normal families and uniqueness, applying the one-variable identity theorem in each coordinate, give the holomorphic limit. Equation \eqref{defect}, the negative slope in \eqref{slope} and the implicit function theorem prove Proposition~\ref{realan}. \hfill$\square$

For a fixed finite-moment law this also shows that failure of strict convexity is possible only at a discrete set of $V>0$. Indeed the analytic nonnegative function $(\cP_V(0,\law)+\cP_V(1,\law))/2-\cP_V(1/2,\law)$ is positive at $V\ge24$ by Proposition~\ref{strict}, and the value at $s=0$ is independent of $V$. Failure on any segment would give affinity throughout $s>0$ by analyticity, hence equality at the midpoint by continuity.

\section{A transverse crossing and a nondifferentiable example}\label{cross}
Here is an application of the statistical formula to the two questions posed in \cite[Conjectures 3.2 and 3.3]{KL}. The numbers of the conjectures refer to the arXiv version.

\begin{prop}\label{klclaim}
Take the quadratic irrationals $\alpha_m=[0;\overline{1^m3}]$ and $\alpha_*=[0;\overline{2}]$. For all sufficiently large $m$, their dimension functions $V\mapsto D_V(\law_{1^m3})$ and $V\mapsto D_V(\law_2)$ have a transverse intersection at some $V_m$. For each such $m$ a frequency using only $1,2,3$ has Hausdorff dimension function nondifferentiable at $V_m$. Its packing and upper box dimension functions are also nondifferentiable there.
\end{prop}

\begin{proof}
Put $z=1/V$, $x=s\log V$, $u=e^{-x}$ and
\[
 A_q(s)=\sum_{l=1}^{q-1}\big(2\sin^2(l\pi/q)/q\big)^s,\quad
 L_a(x,s)=
 \begin{pmatrix}
  0&u^{a-1}&0\\
  u A_{a+2}&0&u A_{a+1}\\
  u A_{a+1}&0&u A_a
 \end{pmatrix}.
\]
In particular $A_1=0,\ A_2=1,\ A_3=2^{1-s},\ A_4=2\cdot 4^{-s}+2^{-s}$. For a word $w$ write
\[
 f_w(x,s)=|w|^{-1}\log\operatorname{spr}(L_{w_1}\cdots L_{w_{|w|}}),
\]
where $\operatorname{spr}$ denotes spectral radius. We use only $w=1,2,w_m=1^m3$.
Let $t=\sqrt2-1,\ x_0=-\log t$. At $(x_0,0)$ the Perron eigenvalues of $L_1,L_2$ both equal $1$. Indeed
\begin{align*}
 \det(I-L_1)&=1-uA_3-u^2,\\
 \det(I-L_2)&=(1-u)(1-u^2 A_4)-u^3 A_3^2.
\end{align*}
At $u=t$ positive right eigenvectors are $(1,1,t)^\top$ and $(t,1,2t^2/(1-t))^\top$. The local roots $f_j(X_j(s),s)=0$, $j=1,2$, satisfy
\[
 X_1'(0)=-\frac{\log 2}{1+t},\qquad
 X_2'(0)=-\frac{3-t}{4}\log 2,\qquad
 \Delta=X_2'(0)-X_1'(0)=\frac{3t-1}{4}\log2>0
\]
by differentiating the two determinants. The left Perron vector of $L_1$ is also $r=(1,1,t)^\top$. With $\Pi$ its variable Perron projection and $B=\tr(\Pi L_3)$, we obtain
\[
 A=-\partial_x f_1(x_0,0)=\frac{2t(1+t)}{2+t^2},\quad
 B_0=B(x_0,0)=\frac{4t+7t^2+2t^3}{2+t^2}=\frac3{2+t^2}>1.
\]
On a fixed neighborhood of the base point, for some $\gamma<1$,
\begin{equation}\label{perron}
 (m+1) f_{w_m}=m f_1+\log B+O_{C^2}(\gamma^m).
\end{equation}
Indeed $\exp(-m f_1)L_1^m L_3=\Pi L_3+O_{C^2}(\gamma^m)$ by the simple dominant eigenvalue and the spectral gap of the primitive matrix $L_1$. The rank-one limit has simple nonzero eigenvalue $B$ bounded away from zero. The derivative bounds also follow by taking a slightly smaller neighborhood in the analytic spectral projection formula. In particular the $C^2$ bounds for $f_w$ are uniform in these words.

\head{Comparison with the actual pressures}
For digits at most $3$, the number $c_e$ of elementary steps in a length-$n$ path $e$ is at most $2n$. Put $h_e=\sum_i\log(2\sin^2(l_i\pi/q_i^{\rm step})/q_i^{\rm step})$, summed over its elementary steps. Equations \eqref{phase}, \eqref{rho}, \eqref{weight} give
\begin{equation}\label{expansion}
 \log(|B_e|/4)=c_e\log z+h_e+R_e(z),\quad
 |R_e(z)|\le C n z,\quad |R'_e(z)|\le C n
\end{equation}
for $z>0$ small. To check this, write $\beta=\arcsin(2z\cos t\sin\theta/\sqrt{1+4z^2\sin^2\theta})$. At $z=0$ every angle is $l_i\pi/q_i^{\rm step}$ in the interior of the chain, $\rho_i=q_i^{\rm step}$ and $zS_{i,i+1}=1$ by continuous extension. The $z$ derivatives of the angles and pivots are uniformly bounded by the contraction recursions, and $q_i^{\rm step}\le5$. Thus $\log(b_i/z)$ has bounded derivative. The estimate holds first for the derivative product and then for the interval length, since the derivative of the logarithm of a positive integral is a weighted average of logarithmic derivatives.

To keep the three variables independent define, using paths over $w^k$, $n=k|w|$,
\[
 H_w(x,s,z)=\limsup_{k\to\infty}\frac1n
  \log\sum_e \exp\{-x c_e+s(h_e+R_e(z))\}.
\]
This is convex in $(x,s)$ at fixed $z$ by the finite-sum inequality. At $z=0$ the sum uses the product of $L_a$ with initial row $(1,0,1)$ and terminal column of ones. Its limiting logarithm per digit is $f_w$ by primitivity. By \eqref{expansion},
\[
 |H_w-f_w|\le C|s|z,\qquad
 |H_w(x,s,z')-H_w(x,s,z)|\le C |s|\,|z'-z|.
\]
On the physical surface $z=e^{-x/s}$, $s>0$, the function
\[
 F_w(x,s)=\cP_{\exp(x/s)}(s,\law_w)
          = H_w(x,s,e^{-x/s})
\]
is differentiable by Proposition~\ref{realan}. The equality uses \eqref{approx} on repeated words. For $x$ close to $x_0$ and $s\downarrow0$,
\begin{equation}\label{deriv}
 |F_w-f_w|\le Csz,\qquad
 |\nabla F_w-\nabla f_w|\le C(\sqrt z+s|\nabla z|)=O(\sqrt z).
\end{equation}
For the derivative estimate freeze $z$ at the point and take coordinate secants at distance $\sqrt z$ on each side. Convexity brackets the one-sided derivatives of $H_w$ between them. Each secant differs from the corresponding derivative of $f_w$ by $O(\sqrt z)$ by the uniform $C^2$ bound and the value estimate. In a difference quotient of $F_w$ the change of the last argument adds at most $C s|\nabla z|$ in the limit. This proves \eqref{deriv} without differentiating the auxiliary limsup.

\head{The crossing}
Extend $F_w$ to $s=0$ by $f_w(x,0)$. Taking $F_w=f_w$ for $s<0$ gives a $C^1$ extension across the boundary by \eqref{deriv}. Since $\partial_x f_2(x_0,0)<0$, the local curve $F_2(X(s),s)=0$ has $X(0)=x_0$ and $X'(0)=X_2'(0)$. Write $G_m(s)=F_{w_m}(X(s),s)$. By \eqref{perron} and \eqref{deriv},
\[
 G_m(0)=\frac{\log B_0+O(\gamma^m)}{m+1}>0,\qquad
 \lim_{\substack{m\to\infty\\s\downarrow0}}G'_m(s)=-A\Delta<0 .
\]
For the latter identity use $\partial_s f_1=-\partial_x f_1\,X_1'(0)$ at the base point. The intermediate value and mean value theorems give a simple zero with
\[
 s_m\sim\frac{\log B_0}{A\Delta\,m},\qquad
 \log V_m=\frac{X(s_m)}{s_m}\sim\frac{x_0 A\Delta}{\log B_0}\,m .
\]
At the zero the Jacobian of $(F_2,F_{w_m})$ with respect to $(x,s)$ is $(\partial_x F_2)G'_m(s_m)\ne0$. The change $(V,s)\mapsto(s\log V,s)$ has determinant $s/V>0$, and both pressures at fixed $V$ have negative $s$-derivative. Thus the two dimension graphs cross transversely.

Fix such an $m$. Alternate blocks of repeated $w_m$ and repeated $2$, with each new length divided by the total previous length tending to infinity. A fixed finite window sees a negligible fraction of junctions. The two periodic laws are attained at the block ends and all cluster laws lie on their line segment. At every $V$ the pressure of any mixture is affine in the mixture weights, hence its zero lies between the endpoint zeros. Formula \eqref{extrema} gives the pointwise minimum for Hausdorff dimension and maximum for packing and upper box dimensions. The crossing makes all three nondifferentiable at $V_m$.
\end{proof}

\clearpage
\section{The density of states and the slope at zero}\label{dos}
Write $\nu_{\alpha,V}$ for the density of states, defined by
\[
 \int f\,d\nu_{\alpha,V}=\int_{\T}\langle\delta_0,
 f(H_{\alpha,V,\omega})\delta_0\rangle\,d\omega .
\]
The digit law in this appendix is ergodic and belongs to $\mathfrak M$. The coding of the measure itself applies to every irrational. This gives an approach to the other regularity question in \cite[Section 1.4]{CQ}.

\begin{prop}\label{dosclaim}
On one full $\law$-measure set of frequencies, for every $V>0$ the measure $\nu_{\alpha,V}$ is exact dimensional with dimension
\begin{equation}\label{dosslope}
 d_V(\law)=\frac{\ell}{\chi_V(\law)},\qquad
 \ell=\cP_V(0,\law),\qquad
 \chi_V(\law)=-\partial_s^+\cP_V(0,\law)>0 .
\end{equation}
The functions $\chi_V(\law)$ and $d_V(\law)$ are real analytic on $(0,\infty)$. If the first digit $a_1$ is essentially unbounded under $\law$, then
\[
 0<d_V(\law)<D_V(\law)<\frac{\ell}{\ell+\tau}<1
\]
for every $V>0$. If $a_1$ is essentially bounded under $\law$, the same strict inequalities hold for $V\ge24$ and outside a possible discrete exceptional set for $0<V<24$.
\end{prop}

\subsection{The law of a labeled path}
Set $t_n=[0;a_{n+1},a_{n+2},\ldots]$ and
\[
 C_a=\begin{pmatrix}0&1&0\\a+1&0&a\\a&0&a-1\end{pmatrix},\qquad
 h(t)=(t,1,1-t)^\top .
\]
The matrix counts the labeled edges in \eqref{edges}. Since $C_{a_n}h(t_n)=(a_n+t_n)h(t_{n-1})$, start in $\I,\III$ with probabilities $t_0,1-t_0$ and assign to each individual edge $i\to j$ at time $n$ probability
\[
 \frac{h_j(t_n)}{(a_n+t_n)h_i(t_{n-1})}.
\]
Let $\mathbb P_a$ denote this path law. The probability of a particular path $p$ through time $n$ ending in $j$ is
\begin{equation}\label{dosmass}
 \mathbb P_a[p]=\frac{h_j(t_n)}{q_n+q_{n-1}t_n}.
\end{equation}
Indeed $\prod_{i=1}^n(a_i+t_i)=q_n+q_{n-1}t_n$. Write $\pi_V$ for the intersection point of the nested intervals.

\head{Identification on the energy axis}
We claim $(\pi_V)_*\mathbb P_a=\nu_{\alpha,V}$. Give each level-$N$ path ending in $\II,\III$ weight $1/q_N$ and take the energy with $Y_N=0$ on its interval. The mass of each earlier cylinder is \eqref{dosmass} with the tail truncated at $N$, by multiplying the count matrices into $h(0)$. For fixed $n$ these masses converge to \eqref{dosmass}. Approximation of continuous functions by their values on the finitely many level-$n$ intervals, using \eqref{mesh}, gives convergence to $(\pi_V)_*\mathbb P_a$.

By Proposition~\ref{families} the same energies are all roots of $Y_N=0$. The transfer product $M_N$ is over the sites $1,\ldots,q_N$ of the phase-zero potential by the Sturmian recursion \cite[Section 2]{LQW}. A solution with multiplier $\mathrm i$ exists precisely when $M_N$ has eigenvalue $\mathrm i$, equivalently $Y_N=0$ since $\det M_N=1$. The finite measure is therefore the normalized eigenvalue count of the corresponding twisted periodic restriction. For a polynomial of degree $k$, all but at most $2k$ diagonal entries of its value on the restriction equal those for the infinite operator. Each infinite diagonal entry is a translate by $j\alpha$ of a bounded function of the phase with finitely many discontinuities. Equidistribution gives the above phase integral. Polynomial approximation on $[-2,V+2]$ proves the claim.

\subsection{A stationary extension and its contraction rate}
Pass to the two-sided natural extension of the base. Put $y_n=[0;a_n,a_{n-1},\ldots]$. The identity
\[
 (1,y_{n-1},1-y_{n-1})C_{a_n}=(a_n+y_{n-1})(1,y_n,1-y_n)
\]
gives compatible conditional state distributions
\begin{equation}\label{station}
 \frac{(t_n,y_n,(1-y_n)(1-t_n))}{1+y_n t_n}.
\end{equation}
Together with the edge probabilities these define a stationary process on bases and labeled paths. In particular the probability of entering digit $a_n$ in state $\I$, conditional on the whole base, is at most $t_{n-1}\le1/a_n$.

\head{Uniform loss of the initial state}
After five digits, from any entrance one common state has probability at least $1/32$. Indeed there are at most two initial forced digits. At the first free digit $a$, the two families reaching $\I,\III$ have counts between $a/2$ and $2a$. On the remaining word $v$ of length two to four, starting once from each root, the counts are exactly $(q,q',q-q')$ with $q,q'$ the last two denominators of $v$, by the displayed row identity starting at $y=0$. If the tail $t$ at the cut is at least $1/2$, choose $\I$. Otherwise choose $\II$ for last digit $1$ and $\III$ for last digit at least $2$. Indeed $q'/q\ge1/2$ in the first of these latter cases and $q'/q\le1/2$ in the second. The chosen count times $h_j(t)$ is at least $q/4$, while the total weighted count is $q+q't\le2q$. The free digit costs a further factor at most four. This gives the claimed lower bound since the conditional path probabilities telescope.

Couple two copies every five digits until their states agree, and then use identical labels. The waiting time has a uniform geometric tail in units of five digits. Consequently for any two bounded cylinder functions on the joint process, the conditional covariance at separation $n$ tends uniformly to zero given the base. This follows by conditioning on the state at the end of the first window and using the coupling up to the start of the second. The Ces\`aro averages of the correlations of their conditional means tend to the product of the means by base ergodicity. Approximation by cylinder functions proves ergodicity of the joint process.

\head{The typical logarithmic length}
For an edge at time $n$ evaluate the increment $g$ of Appendix~\ref{analytic} on the infinite past by taking limits of finite histories with matching suffixes. Such histories exist since $C_1^5$ is positive. Equation \eqref{past} gives a uniform geometric error in the length of the suffix. Denote the resulting increment by $g_n^\infty(V)$. On the complex neighborhood of each $V_0>0$ it is holomorphic and
\begin{equation}\label{major}
 |g_n^\infty(V)|\le C\big(1+\log(1+a_n)+a_n\id_{\{\text{state at }n-1\text{ is }\I\}}\big).
\end{equation}
This follows from the two formulas for $H_e$, using $\sin(l\pi/q)\ge 2/q$. By \eqref{station} the bound is integrable. Thus $\chi_V=-\E g_1^\infty(V)$ is real analytic. On any path starting in either root, telescoping and \eqref{past} give
\[
 \log|B_{p|_n}|=\log J(p|_n)+O(1)=\sum_{i=1}^n g_i^\infty(V)+O(1)
\]
for every compatible past.

Birkhoff gives $-n^{-1}\log|B_{p|_n}|\to\chi_V$ almost surely on paths starting in either root, and $\chi_V>0$ by \eqref{mesh}. For simultaneity, apply Birkhoff on a countable dense set of $V$ and to the majorant in \eqref{major}. Cauchy estimates give equicontinuity of the averages on compact real intervals. Conditional on the base, the entrance probabilities in \eqref{station} are positive for all states and the forward kernels depend only on the future digits. Thus the root law on future paths is absolutely continuous with respect to this conditional future law. The limit holds for $\law$-almost every one-sided base and $\mathbb P_a$-almost every path, simultaneously in $V$.

Also $|\log h_j(t_n)|\le C+x(S^na)+x(S^{n+1}a)$ since $1-t_n\ge t_{n+1}/2$. The bound is $o(n)$ almost surely by integrability and Borel--Cantelli. Since $\log q_n=R_n(0)+O(1)$, \eqref{dosmass} implies
\begin{equation}\label{entropy}
 -n^{-1}\log \mathbb P_a[p|_n]\longrightarrow\ell
\end{equation}
uniformly over paths of each typical base.

\subsection{Projection and the derivative at zero}
Fix such a base and $V$. Write $\nu=\nu_{\alpha,V}$ and $x=\pi_V(p)$. For almost every path the radii $R_n=2|B_{p|_n}|$ satisfy $\log R_n=-n\chi_V+o(n)$. If $R_{n+1}\le r<R_n$, the entire cylinder at level $n+1$ projects inside $B(x,r)$. Hence by \eqref{entropy},
\[
 \nu(B(x,r))\ge\mathbb P_a[p|_{n+1}]=e^{-(n+1)\ell+o(n)},\qquad
 \limsup_{r\downarrow0}\frac{\log\nu(B(x,r))}{\log r}\le\frac{\ell}{\chi_V}.
\]
This holds for $\nu$-almost every $x$ since $\nu=(\pi_V)_*\mathbb P_a$.

For $0<\eps<\ell$ put
\[
 \Gamma_N=\{p: |B_{p|_n}|\ge e^{-n(\chi_V+\eps)}\text{ for every }n\ge N\},
 \qquad \nu_N=(\pi_V)_*(\mathbb P_a|_{\Gamma_N})=f_N\nu .
\]
The length limit gives $\mathbb P_a(\Gamma_N)\uparrow1$, whence $\nu_N\uparrow\nu$. The Radon--Nikodym derivatives satisfy $0\le f_N\le f_{N+1}\le1$ simultaneously off a null set, and $\int f_N\,d\nu\uparrow1$, so $f_N\uparrow1$ almost everywhere.
For $r_n=e^{-n(\chi_V+\eps)}/4$ the ball $B(x,r_n)$ meets at most two level-$n$ intervals of length at least $4r_n$ in each disjoint family of Proposition~\ref{families}. Cover its preimage in $\Gamma_N$ by the corresponding cylinders. Uniformity in \eqref{entropy} gives, for $n\ge N$ sufficiently large,
\[
 \nu_N(B(x,r_n))\le4e^{-n(\ell-\eps)} .
\]
By differentiation of measures, $\nu_N(B(x,r))/\nu(B(x,r))\to f_N(x)$ for every $N$ on a common set of full $\nu$-measure. At such a point with $f_N(x)>0$ for some $N$, for all sufficiently large $n$ and $r_{n+1}<r\le r_n$,
\[
 \nu(B(x,r))\le\frac{2\nu_N(B(x,r_n))}{f_N(x)}
 \le\frac{8e^{-n(\ell-\eps)}}{f_N(x)},\qquad
 -\log r\le(n+1)(\chi_V+\eps)+\log4 .
\]
The lower local dimension is at least $(\ell-\eps)/(\chi_V+\eps)$. Intersecting the full sets for a sequence $\eps\downarrow0$ proves exact dimensionality.

For every $s\ge0$ the paths with $|B_{p|_n}|\ge e^{-n(\chi_V+\eps)}$ have probability at least $1/2$ eventually. By \eqref{entropy} they number at least $e^{n(\ell-\eps)}/2$. Thus
\begin{equation}\label{tangent}
 \cP_V(s,\law)\ge\ell-s\chi_V.
\end{equation}
To prove tangency, truncate the finite increments from below at $-K$, $K>0$, and set
\[
 T_n^K=\sum_{i=1}^n\max\{g(p|_{i-1},e_i),-K\}.
\]
The summands are bounded by a constant depending on $K,V$ by \eqref{past}. As above, on one full set of bases,
\[
 \lim_n n^{-1}\E_a T_n^K=\E\max\{g_1^\infty(V),-K\}
\]
for positive integer $K$. Here $\E_a$ uses $\mathbb P_a$, and the assertion follows by Birkhoff and bounded convergence. The same countable dense set argument works since truncation is Lipschitz on the real axis.

Reveal the initial state and then one labeled edge at a time. The differences of the Doob martingale for $T_n^K$ are uniformly bounded by $C_{K,V}$. Indeed, for any two outcomes at the current revelation, couple their futures as above. The expected cost difference through agreement is bounded by the uniform bound on the mean waiting time times twice the summand bound, including the current term. After agreement the total difference is bounded by the geometric series in \eqref{past}. Hence the conditional exponential moment bound for bounded centered differences gives
\[
 \log\E_a e^{sT_n^K}\le s\E_a T_n^K+C'_{K,V}(n+1)s^2.
\]
By \eqref{entropy} and $\log |B_{p|_n}|\le T_n^K+O(1)$,
\begin{align*}
 Z_n(s)&\le e^{n\ell+o(n)+O(s)}\E_a e^{sT_n^K},\\
 \cP_V(s,\law)&\le\ell+s\E\max\{g_1^\infty(V),-K\}+C'_{K,V}s^2
 \quad (s>0).
\end{align*}
Subtract $\ell$, divide by $s$ and let $s\downarrow0$ before $K\to\infty$. Integrability in \eqref{major} and \eqref{tangent} prove \eqref{dosslope}. Strict convexity gives strict inequality in \eqref{tangent} for $s>0$, so the zero exceeds $\ell/\chi_V$. Proposition~\ref{strict} and the last paragraph of Appendix~\ref{analytic} give the stated regimes. \hfill$\square$

\section{Small coupling uniformly in frequency}\label{small}
Luna \cite{Luna} proved convergence to one for bounded-type frequencies. The estimate below uses only a subset of paths. The constant in Lemma~\ref{angle} tends to one, so the distortion bound at fixed $V$ by itself gives no uniform limit.

\begin{prop}\label{smallclaim}
For irrational frequencies in $(0,1)$,
\[
 \lim_{V\downarrow0}\ \inf_{\alpha\notin\mathbb Q}
     \dH\Sigma_{\alpha,V}=1 .
\]
\end{prop}

\begin{proof}
Fix a large integer $k$. Partition any word of length $n\ge2k$ into blocks $v$ of lengths between $k$ and $2k$. Use the rule of Section~\ref{box} at all cuts, both roots initially and final state $\I$. Write $q(v)$ for the convergent denominator of the block alone, with $q(\varnothing)=1$.

\head{Keeping a fixed fraction of the paths}
For each block at least $c_0 q(v)$ paths are available by \eqref{restrict} at $s=0$, with a numerical $c_0>0$ independent of $k$. One can evaluate that estimate at $V=1$ since it counts paths. Conversely, the number over a word $u$ from any initial state to arbitrary targets is at most $Cq(u)$ by \eqref{backward} at $s=0$.

Choose $0<\delta<1/4$ sufficiently small and an integer $A$ sufficiently large, both depending on $k$. At a digit $a>A$ discard the forced transition from $\I$ and all labels outside $\delta\le l/q\le1-\delta$. Here $q$ is the step index. At a position $v=uaw$ the loss is at most
\[
 Cq(u)(1+\delta a)q(w)\le C(A^{-1}+\delta)q(v),
\]
since $q(uaw)\ge a q(u)q(w)$ by the continuant formula. Make the sum of these losses at most $c_0 q(v)/4$ by requiring $2k C(A^{-1}+\delta)\le c_0/4$. Enlarge $A$ to ensure that the remaining large steps satisfy
\[
 \delta\pi/2\le\theta_i\le\pi-\delta\pi/2
\]
by $|\theta_i-l\pi/q|\le\pi/q$.

For a block with no large digit discard also those paths for which both conditions hold,
\[
 \bigl((\forall i,\ l_i=1)\ \text{or}\ (\forall i,\ l_i=q_i^{\rm step}-1)\bigr)
 \quad\text{and}\quad
 \sigma_i=+1\ \text{at every step after the first}.
\] There are at most twelve such paths. Indeed each transition out of $\III$ has one negative step. Thus $\III$ may occur as an entrance only at the first step, and possibly as the final target. The internal states otherwise alternate between $\I$ and $\II$. Given the initial state, the last target has at most two choices, and there are at most two label strings. Since $q(v)$ grows at least at the Fibonacci rate, for all sufficiently large $k$ there remain at least $c_0 q(v)/2$ paths in every block.

\head{Separation from the two endpoints}
For fixed $k$ and all sufficiently small $V$, every elementary angle $\theta_i$ inside a retained block stays in $[b_k,\pi-b_k]$ for some $b_k>0$, with arbitrary exterior angles. Otherwise take a sequence $V\to0$ with an angle tending to an endpoint. The number of elementary steps in a block is bounded by $2kA$. Extract a subsequence with fixed positions of large steps, fixed choices on all other steps and convergent angles. Large steps already stay in the interior.

At any remaining step with $\theta_i\to0$, equation \eqref{phase} forces $l_i=1$ and both signed arcsines to tend to $\pi/2$. Since the absolute value of the argument in \eqref{beta} is bounded by $|\cos t|$, the right neighbor tends to $0$, and the left one to $0$ for sign $+$ or to $\pi$ for sign $-$. At $\theta_i\to\pi$ the same reasoning forces $l_i=q_i^{\rm step}-1$ and reverses the endpoints. Thus the property of tending to an endpoint propagates in both directions. A large step anywhere gives a contradiction. Otherwise, propagation to the right implies that all internal endpoints must be the same. Every sign after the first is positive and every label is forced, exactly the discarded case.

\head{A derivative estimate from the free recurrence}
Use terminal $\theta_m\in[\pi/3,2\pi/3]$ on the entire path. For a fixed block of $h$ elementary steps, renumber its indices $0,\ldots,h-1$. Write $d$ for the incoming correction $w_{-1,0}^2/\rho_{-1}$, taken as zero at the root. By \eqref{rho}, $d\in[0,1]$. Uniformly in the whole word, as $V\downarrow0$ with $k$ fixed,
\[
 w_{i,i+1}=1+o_k(1),\qquad D_i=q_i^{\rm step}+o_k(1).
\]
These follow from the interior bounds and \eqref{partials}. Define
\[
 u_{-1}=d,\quad u_0=1,\qquad
 u_{i+1}=q_i^{\rm step}u_i-\sigma_i u_{i-1}.
\]
Then $u_{i+1}\ge u_i\ge1$ and
\[
 \prod_{i=0}^{h-1}\rho_i=(1+o_k(1))u_h.
\]
Indeed the first pivot is $D_0-\sigma_0 d$. In \eqref{rho} the difference of $\rho_i$ from $u_{i+1}/u_i$ is bounded by the preceding difference plus $o_k(1)$ because both pivots are at least one. There are at most $2kA$ steps, independent of their indices.

Convert each pair $(f,g)=(u_{i-1},u_i)$ at a digit boundary to the pair $(X,Y)$ given by
\[
 (f,g-f)\quad\text{in }\I,\qquad
 (g-f,g)\quad\text{in }\II,\qquad (f,g)\quad\text{in }\III.
\]
The table \eqref{edges} now gives $(X,Y)\mapsto(Y,X+aY)$ in all cases. In particular a run of $a-1$ steps $(2,+)$ carries $(f,g)$ to $(f+(a-1)(g-f),g+(a-1)(g-f))$. Initially both $X,Y$ belong to $[0,1]$. At the end $Y=q(v)Y_{\rm in}+p(v)X_{\rm in}\le2q(v)$, with $p(v)$ the convergent numerator, and $X\le Y$. Hence $u_h\le X+Y\le4q(v)$. It follows for small enough $V$, uniformly in $v$, that
\[
 \prod_{i=0}^{h-1}\frac{w_{i,i+1}}{\rho_i}\ge\frac1{8q(v)} .
\]
In the angle derivative of the whole path the sole remaining factor for $dE/dv_m$ is $\sin\theta_0/\sin\theta_m\ge\sin b_k$, where $\theta_0$ is now the first angle of the entire word. Integrating over $-1\le v_m\le1$ yields the length lower bound $2\sin b_k\prod_v (8q(v))^{-1}$.

\head{Conclusion}
Retained choices concatenate freely at the prescribed cuts. For $0<s<1$ we have
\[
 Z_n(s)\ge (2\sin b_k)^s
     \prod_v\left(\frac{c_0}{2\cdot8^s}q(v)^{1-s}\right).
\]
Given $s\in(0,1)$, take $k$ so large that every factor exceeds two, and then $V$ sufficiently small depending only on $k$. This gives $\liminf_n s_n\ge s$ for every frequency, proving the claim by Section~\ref{dims}.
\end{proof}

\head{A quantitative version}
The same argument gives, with numerical constants and for sufficiently small $V$,
\begin{equation}\label{quant}
 \inf_{\alpha\notin\mathbb Q}\dH\Sigma_{\alpha,V}\ge 1-CV^{1/50}.
\end{equation}
The exponent here is only a bound. We give details separately so that the limit above does not require a rate.

Take $A=\lceil C_1 k\rceil,\ \delta=c_1/k$ with $c_1$ small and then $C_1$ large. Apply the same exclusions as before. In addition, for every contiguous subword $u$ of a block $v$ with $q(u)\ge k^3$, exclude the two extreme label patterns with signs positive after the first elementary step, as in the preceding proof. There are at most twelve such paths on $u$. Writing $v=v_1uv_2$, the number excluded for this position is at most
\[
 C q(v_1) q(v_2)\le C q(v)/k^3 .
\]
There are at most $4k^2$ positions including all lengths. A fraction at least $c_0/4$ in units of $q(v)$ still remains for large $k$.

We claim $b_k=k^{-22}$ works for these paths. A large step is already at distance $\ge\delta\pi/2$ from either endpoint. Around a given small digit grow a contiguous word $u$ of digits $\le A$ within its block until $q(u)\ge k^3$ or until it is maximal there. Then $q(u)\le (A+1) k^3$ by the continuant recursion at either end. Moreover
\[
 \prod_{a\in u}(a+2)\le 3^{|u|}q(u)\le 9q(u)^5\le C k^{20},
\]
using $q(u)\ge 2^{(|u|-1)/2}$.

Indeed, suppose a step inside the starting digit is within $k^{-22}$ of an endpoint. For a step with index $q$ and angle at distance $b$ from an endpoint, $qb<\pi/2$ forces the corresponding extreme label. At the lower endpoint
\[
 qb=(\pi/2-\beta(\psi,\theta))+(\pi/2-\sigma\beta(\phi,\theta)).
\]
The two nonnegative terms control the distances of the two neighbors to the specified endpoints in the previous proof. For example $\beta(\psi,\theta)>0$ implies $\beta(\psi,\theta)\le\pi/2-\psi$ by \eqref{beta}. At the upper endpoint reverse the signs. Thus the sum of the two distances is at most $qb$.

Propagating in either direction costs a factor at most $a+2$ through a digit $a$, even for a partial run. For a single step this is immediate. Along a run $(2,+)$, the first new distance is at most twice the current one, and successive differences of distances are nonincreasing by the sum inequality. So crossing $r$ consecutive such steps costs at most $r+1\le a$. An unchanged pair costs one. At each use of the rule the previously obtained bounds give $qb\le 2k^{-22}\prod_{a\in u}(a+2)=O(k^{-2})$. The extra factor two covers an unfinished run of steps with $q=2$. This verifies the condition $qb<\pi/2$ by induction, and the same distance bound holds for the first outside neighbor. Propagation forces the excluded extreme pattern on $u$ if $q(u)\ge k^3$. Otherwise a neighboring large step exists, since the complete block has denominator at least $k^3$. Its distance cannot be $O(k^{-2})$. This proves the claimed separation.

For $V\le k^{-50}$, \eqref{partials} and the formula for $w$ give
\[
 |D_i-q_i^{\rm step}|+|1-w_{i,i+1}|\le C V k^{44}.
\]
The derivative bound for $\beta_\theta$ here uses $2V/(V^2+4\sin^2\theta)$ and allows a root neighbor. With $h\le2kA$, the logarithmic error in comparing the block product to $1/u_h$ is at most $C h^2 V k^{44}=O(k^{-2})$ by the same pivot recursion. The lower estimate $1/(8q(v))$ follows. In the concluding product take $s=1-C_2/k$ with $C_2$ large enough using $q(v)\ge 2^{(k-1)/2}$ and the count $c_0 q(v)/4$. Taking $k=\lfloor V^{-1/50}\rfloor$ proves \eqref{quant}. \hfill$\square$

\clearpage
\head{AI disclosure}Yiran Lv directed the research. OpenAI Codex contributed substantially to the mathematical derivations and the writing. Human review has covered parts of the manuscript and remains incomplete. The proofs await independent verification, in particular the uniform distortion estimates and the arguments in Appendices A--D.

\end{document}